\pdfoutput=1
\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{array}
\usepackage{enumitem}
\usepackage{xcolor}
\usepackage{xurl}
\usepackage{hyperref}
\usepackage{microtype}
\makeatletter
\def\paragraph{\@startsection{paragraph}{4}\z@{.65\linespacing\@plus.2\linespacing}{-.5em}{\normalfont\bfseries}}
\makeatother

\setlist[itemize]{leftmargin=*,itemsep=3pt,topsep=4pt}
\setlist[enumerate]{leftmargin=*,itemsep=3pt,topsep=4pt}

\hypersetup{
  colorlinks=true,
  linkcolor=blue!60!black,
  citecolor=blue!60!black,
  urlcolor=blue!60!black,
  pdftitle={Symmetry Breaking, Negative-Type Kernel Obstructions, and Minimal Four-Clique Decompositions in Ptolemaic Graph Relaxations},
  pdfauthor={Justin Bronder}
}

\newtheorem{theorem}{Theorem}[section]

\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{problem}[theorem]{Open Problem}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\R}{\mathbb{R}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\COP}{\mathcal{COP}}
\newcommand{\CAT}{\mathrm{CAT}(0)}

\title[Symmetry Breaking and Fano Obstructions in Ptolemaic Relaxations]{Symmetry Breaking, Negative-Type Kernel Obstructions, and Minimal Four-Clique Decompositions in Ptolemaic Graph Relaxations}

\author{Justin Bronder}
\address{Corabo Inc., San Jose, CA, USA (ORCID: 0009-0006-0452-8314)}
\email{bronder@corabo.com}
\date{December 30, 2026}

\begin{document}

\begin{abstract}
For a finite graph $G = (V, E)$, let $\kappa_P(G)$ and $\kappa(G)$ denote the maximum edge-distance sum over symmetric pseudometrics satisfying Zhou's copositive normalization $\mathbf{1}\mathbf{1}^\top - 2D \in \COP_{|V|}$ and, respectively, Ptolemy's inequality or the $\CAT$ condition, and let $L(G)$ be the optimal three-site tripod lower bound. On the exceptional $35$-vertex Johnson graph $J(7,3)$, we prove $\mathrm{MaxCut}(J(7,3)) = 126$, establish global tripod equality $L(J(7,3)) = 648/5$ across all $3^{35}$ three-colorings via degree-$12$ cut parity and $21$-clique deficit bounds, and prove the two-step symmetry-breaking chain $\kappa_P^{S_7}(J(7,3)) = \frac{1575(8 - 3\sqrt{2})}{46} < \frac{100489}{780} < \frac{648}{5}$ from $S_7$-invariance through the full-Fano ceiling to a punctured-Fano partition. Conversely, we explain why $S_7$-invariant degree-$2$ and degree-$3$ moment relaxations stall at $525/4$ via the rank-$14$ negative-type Bose--Mesner kernel metric $d_0 = (5/8, 5/12, 5/8)$ and a signed eight-polytabloid zero-diagonal fluctuation repairing Ptolemy in expectation while annihilating all $21$ $K_5$ copositive forms. For $K_4$-decomposed graphs, we resolve Tomar's padded-Fano question by proving $\kappa(F_7) = \kappa_P(F_7) = L(F_7) = 39601/1456$ with unique equality on the $21$-element $\mathrm{PSL}(2,7)$ tripod orbit, prove $K_4$-partition uniqueness across all seven minimal ($t = 7$) obstructions, establish local conical tripod isolation across all $13$ automorphism orbits, close six of the seven $t = 7$ classes in zero-float rational arithmetic, and certify the universal bracket $39/80 < g_4(7) = 28 - \kappa_P(G_{\#01}) \le 1167/1456$.
\end{abstract}

\maketitle

\section{Introduction}
\label{sec:intro}

Let $G = (V, E)$ be a finite simple graph. A symmetric function $d : V \times V \to \R_{\ge 0}$ with $d(u, u) = 0$ is an \emph{admissible Ptolemaic pseudometric} on $G$ if it satisfies the triangle inequality, the four-point Ptolemy inequality
\begin{equation}
  \label{eq:ptolemy}
  d(a, c)\, d(b, e) \;\le\; d(a, b)\, d(c, e) + d(a, e)\, d(b, c) \qquad \text{for all } a, b, c, e \in V,
\end{equation}
and Zhou's continuous copositive quadratic-capacity normalization \cite{Dur10,Zho26}
\begin{equation}
  \label{eq:cq}
  C_q(d) \;:=\; \max_{\lambda \in \Delta_{|V|}} 2 \sum_{u \in V} \sum_{v \in V} \lambda_u \lambda_v\, d(u, v) \;\le\; 1,
\end{equation}
where $\Delta_{|V|} := \{\lambda \in \R_{\ge 0}^V : \sum_{u \in V} \lambda_u = 1\}$; by homogeneity, \eqref{eq:cq} is equivalent to $\mathbf{1}\mathbf{1}^\top - 2D \in \COP_{|V|}$ (the cone of $|V| \times |V|$ copositive matrices) for $D = (d(u,v))_{u,v \in V}$. Because every $\CAT$ metric space is Ptolemaic \cite[Theorem~1.3]{FLS07}, maximizing the linear edge sum $F(d) := \sum_{\{u,v\} \in E} d(u, v)$ yields the unconditional relaxation chain
\begin{equation}
  \label{eq:chain}
  \mathrm{MaxCut}(G) \;\le\; L(G) \;\le\; \kappa(G) \;\le\; \kappa_P(G) \;\le\; \kappa_m(G),
\end{equation}
where $L(G)$ is the supremum of $F(d)$ over normalized three-legged $\CAT$ star trees (tripods) \cite{WCLG26,Win26a,Win26b}, $\kappa(G)$ ranges over all normalized $\CAT$ pseudometrics \cite{Gre26a,Li26}, $\kappa_P(G)$ ranges over all admissible Ptolemaic pseudometrics, and $\kappa_m(G)$ ranges over all normalized symmetric pseudometrics satisfying \eqref{eq:cq} \cite{Zho26,Tom26a,Tom26b}. Restricting instead to normalized negative-type ($\ell_2^2$) pseudometrics ($w^\top D w \le 0$ for all $w \in \mathbf{1}^\perp$ and $C_q(d) \le 1$) defines $\kappa_{\mathrm{neg}}(G) \le \min\bigl(\kappa_m(G), \mathrm{SDP}_{\mathrm{GW}}(G)\bigr)$, which need not upper-bound $\kappa(G)$ on general graphs, although on all Johnson graphs $\kappa_{\mathrm{neg}}(J(n,k)) = \mathrm{SDP}_{\mathrm{GW}}(J(n,k)) = \kappa_m(J(n,k))$ \cite[\S 6]{Tom26b}. Beyond intrinsic metric curvature, $\kappa(G)$ and $\kappa_P(G)$ control conditional spectral-duality ceilings for the asymptotic rank of graph tensors \cite{Zho26,Zho26b,Tom26a,Bro26a,Bro26b,Bro26c,Bro26d}.

In two recent December~27, 2026 preprints, Tomar \cite{Tom26a,Tom26b} highlighted two geometric regimes where negative-type and semidefinite relaxations diverge strictly from $\kappa_P(G)$, both governed by the seven-point Fano plane $\mathrm{PG}(2,2)$:

\begin{enumerate}
  \item \textbf{The exceptional Johnson graph $J(7,3)$:} On the $35$-vertex, $210$-edge Johnson graph $J(7,3)$ ($V = \binom{[7]}{3}$, adjacency $|T \cap T'| = 2$), Tomar \cite[Theorems~6.3 and~6.11]{Tom26b} proved that $J(7,3)$ and $J(8,4)$ are the unique Johnson graphs satisfying $\kappa_P < \kappa_m$, establishing $\kappa(J(7,3)) \le \kappa_P(J(7,3)) \le \frac{525}{4} - \frac{1}{45000}$ alongside the star-averaging inequality $\kappa_P(J(8,4)) \le \frac{8}{3}\kappa_P(J(7,3))$. Independently, \cite[\S 8.9]{Tom26a} recorded a $(90, 36, 36)$ three-partition witnessing $L(J(7,3)) \ge \frac{648}{5} = 129.6$, leaving open global equality $L(J(7,3)) = \frac{648}{5}$, the value of $\mathrm{MaxCut}(J(7,3))$, the symmetry-breaking gap below $S_7 = \mathrm{Aut}(J(7,3))$, and why $S_7$-invariant moment relaxations collapse to $\frac{525}{4} = 131.25$.
  \item \textbf{Minimal ($t = 7$) non-$(2,2)$-bipartitionable $K_4$-decompositions and $F_7$:} Motivated by triangle-decomposed graphs ($s = 3$), where Lepiarz \cite{Lep26a,Lep26b} proved the sharp uniform gap $c_3^* = \frac{11}{20}$ and Grenfell \cite{Gre26b} proved $\lim_{t \to \infty} g_3(t) = \frac{3}{4}$, consider simple graphs $G$ edge-partitioned into $t$ copies of $K_4$ ($s = 4$, $|E(G)| = 6t$). Cutting every $K_4$ as $(2, 2)$ achieves $4t$ iff $G$ is \emph{$(2,2)$-bipartitionable}, which holds whenever $t \le 6$ \cite[Theorem~5.4(1)]{Tom26b}. For each $t \ge 7$, define $g_4(t) := \min_G (4t - \kappa_P(G))$ and $g_4^L(t) := \min_G (4t - L(G))$ over all non-$(2,2)$-bipartitionable $t$-clique $K_4$-decomposed simple graphs $G$, and set $c_4^* := \inf_{t \ge 7} g_4(t)$. At $t = 7$ ($4t = 28$), adjoining one private vertex $w_i$ to each of the seven Fano lines $L_i$ forms the $14$-vertex, $42$-edge \emph{padded Fano graph} $F_7$ ($\mathrm{Aut}(F_7) \cong \mathrm{PSL}(2,7)$, order $168$) with $\mathrm{MaxCut}(F_7) = 27$ and $L(F_7) = \frac{39601}{1456} = 28 - \frac{1167}{1456} \approx 27.198489$. In \cite[Table~1, \S 7.1, Theorem~7.2(1), Proposition~7.3, Theorem~7.6, and Open Problem~11.1]{Tom26b}, Tomar proved $g_4^L(t) = 1 - \frac{(5t-1)^2}{8t(t+1)(2t-1)}$, classified the seven $t = 7$ obstructions and their $\mathrm{MaxCut}$/$L$ values, left $\kappa(F_7)$ and $\kappa_P(F_7)$ open at $L(F_7) = \frac{39601}{1456}$ (supplying the $\frac{1167}{1456}$ upper endpoint for $g_4(7)$ and $c_4^*$), proved $c_4^* \ge \frac{1}{30}$, and posed determining $c_4^* \in [\frac{1}{30}, \frac{1167}{1456}]$ and whether $\lim_{t \to \infty} g_4(t) = 1$.
\end{enumerate}

\subsection{Main Results and Reader's Guide}
\label{subsec:results}

We prove unconditionally that $L(J(7,3)) = \frac{648}{5}$ via an elementary degree-$12$ cut-parity and $21$-clique deficit argument, establish a two-step Punctured-Fano symmetry-breaking chain $\kappa_P^{S_7}(J(7,3)) = \frac{1575(8 - 3\sqrt{2})}{46} < \frac{100489}{780} < \frac{648}{5}$, characterize the rank-$14$ negative-type Bose--Mesner kernel obstruction and signed eight-polytabloid zero-diagonal fluctuation $\Xi$ pinning $S_7$-invariant degree-$2$ and degree-$3$ relaxations at $\frac{525}{4}$, resolve Tomar's padded-Fano question \cite[Table~1 and \S 7.1]{Tom26b} by proving $\kappa(F_7) = \kappa_P(F_7) = \frac{39601}{1456}$ with unique equality on the $21$-element $\mathrm{PSL}(2,7)$ tripod orbit, and establish universal local conical tripod isolation across all $13$ automorphism orbits of the remaining $t = 7$ $K_4$-obstructions together with complete zero-float closure of six of the seven classes (\textup{\#02} ($F_7$), \textup{\#03}, \textup{\#04}, \textup{\#05}, \textup{\#06}, and \textup{\#07}) and an unconditional zero-float universal bracket $\frac{39}{80} < g_4(7) = 28 - \kappa_P(G_{\#01}) \le \frac{1167}{1456}$ ($> 14.6\times$ Tomar's $\frac{1}{30}$ floor). Table~\ref{tab:summary} summarizes each result and its verification tier.

\begin{table}[ht]
\centering
\caption{Summary of main results and verification tiers.}
\label{tab:summary}
\footnotesize
\begin{tabular}{@{} >{\raggedright\arraybackslash}p{0.23\textwidth} >{\raggedright\arraybackslash}p{0.34\textwidth} >{\raggedright\arraybackslash}p{0.31\textwidth} @{}}
\toprule
\textbf{Graph / Regime} & \textbf{Result} & \textbf{Verification Tier} \\
\midrule
Cross-block Ptolemy margin transport (\S\ref{sec:prelim}) & $|d_{A,i}^{(B)} d_{A,k}^{(C)} - d_{A,k}^{(B)} d_{A,i}^{(C)}| \le \bar{d}_{BC}\, d(i,k)$ on $B \times C$ (Theorem~\ref{thm:cross-block}) & Hand-checkable + Lean~4 (\textup{\texttt{Basic.lean}}) \\
\addlinespace[2pt]
$J(7,3)$ two-step Fano symmetry breaking (\S\ref{sec:j73-sym}) & $\mathrm{MaxCut} = 126$; $\kappa_P^{S_7} = \frac{1575(8-3\sqrt{2})}{46} < \frac{100489}{780} < \frac{648}{5}$ (Theorems~\ref{thm:j73-s7}--\ref{thm:j73-fano-apex}) & Hand-checkable + Lean~4 (\textup{\texttt{Johnson73.lean}}) + $\Q(\sqrt{2})$ $LDL^\top$ \\
\addlinespace[2pt]
$J(7,3)$ global tripod equality (\S\ref{subsec:j73-global-L}) & $L(J(7,3)) = \frac{648}{5}$ across all $3^{35}$ three-colorings (Theorem~\ref{thm:j73-L}) & Hand-checkable parity/deficit + pure-stdlib Python ($0.16$\,s) \\
\addlinespace[2pt]
$J(7,3)$ $S_7$ moment barrier at $525/4$ (\S\ref{sec:j73-kernel}) & $21$-$K_5$ identity; rank-$14$ kernel $d_0$; zero-$K_5$ $\Xi$ Ptolemy repair $+\frac{4}{315}$ (Theorem~\ref{thm:j73-kernel}) & Hand-checkable + Lean~4 + $103$-orbit cert (\textup{\texttt{j73\_s7\_deg2\_exact.json}}) \\
\addlinespace[2pt]
Padded Fano $F_7$ exact constant (\S\ref{sec:f7}) & $\kappa(F_7) = \kappa_P(F_7) = L(F_7) = \frac{39601}{1456}$; unique $21$-tripod $\mathrm{PSL}(2,7)$ orbit (Theorem~\ref{thm:f7}) & Lean~4 SOS/KKT (\textup{\texttt{PaddedFanoF7.lean}}) + $4$-stage zero-float certs \\
\addlinespace[2pt]
$t = 7$ $K_4$-obstructions census \& GW gap (\S\ref{sec:t7}) & $235{,}199$ dual packings $\to$ $7$ classes, unique $K_4$-partition; $\mathrm{SDP}_{\mathrm{GW}}(G_{\#06}) = 28$ (Propositions~\ref{prop:t7-unique}--\ref{prop:g06-gw}) & Pure-stdlib zero-float Python (\textup{\texttt{verify\_t7\_k4\_obstructions.py}}) \\
\addlinespace[2pt]
$t = 7$ universal Stage~1, $6/7$ closure \& $g_4(7)$ floor (\S\ref{subsec:t7-closure}) & Strict local isolation on all $13$ orbits; $\kappa_P \le \frac{39601}{1456}$ on $\#02\text{--}\#07$; $\frac{39}{80} < g_4(7) \le \frac{1167}{1456}$ (Theorem~\ref{thm:t7-partial}) & Zero-float Python + rational certs ($< 3.0$\,MiB per file) \\
\bottomrule
\end{tabular}
\end{table}

\paragraph{Checkability and Conceptual Bridge.}
Sections~\ref{sec:prelim}, \ref{sec:j73-sym}, and~\ref{sec:j73-kernel} (apart from the sub-second pure-stdlib complement-cut checks $\mathrm{MaxCut}(J(7,3) \setminus F_1) = 81$ and $\mathrm{MaxCut}(J(7,3) \setminus C_8^*) = 76$, the $5{,}040$-element $S_7$ average \eqref{eq:ptolemy-repair}, and the auxiliary $103$-orbit dual replay) are self-contained and human-checkable. Notice the complementary roles played by $\mathrm{PG}(2,2)$ across the two parts of the paper: on $J(7,3)$ (\S\ref{sec:j73-sym}), placing the apex color class on a \emph{complete} seven-line Fano plane $F_1 \subset \binom{[7]}{3}$ forces every complement vertex to have odd degree~$9$ and caps the tripod objective at $\frac{100489}{780}$, whereas \emph{puncturing} $F_1$ by deleting one line ($6$ triples, stabilizer $S_4$ of order~$24$) unlocks $(2, 2, 1)$ splits across $18$ of the $21$ pair-cliques and reaches $\frac{648}{5}$. Conversely, on $K_4$-decomposed graphs at $t = 7$ (\S\S\ref{sec:f7}--\ref{sec:t7}), the padded Fano graph $F_7$ achieves $\kappa(F_7) = \kappa_P(F_7) = \frac{39601}{1456}$, with equality precisely on the $21$ point-line flags of $\mathrm{PG}(2,2)$.

\section{Preliminaries, Tripod Envelope, and Cross-Block Ptolemy Transport}
\label{sec:prelim}

\subsection{Three-Site Tripod Metrics and Valid Copositive-Metric Inequalities}
\label{subsec:tripod}

For any three-partition $V = A \sqcup B \sqcup C$ of $G = (V, E)$ with cross-edge counts $x = e(A, B)$, $y = e(A, C)$, and $z = e(B, C)$ sorted as $a \ge b \ge c \ge 0$, assigning blocks $A, B, C$ to the three leaves of a $\CAT$ tripod tree with leg lengths $(\alpha_A, \alpha_B, \alpha_C) \in \R_{\ge 0}^3$ induces the pseudometric $d(u, v) = \alpha_X + \alpha_Z$ for $u \in X \ne Z \ni v$ and $d(u, v) = 0$ within each block. Optimizing $(\alpha_A, \alpha_B, \alpha_C)$ subject to $C_q(d) \le 1$ yields the tripod functional \cite{WCLG26,Tom26b}
\begin{equation}
  \label{eq:omega}
  \omega(x, y, z) \;:=\;
  \begin{cases}
    \dfrac{(ab + bc + ca)^2}{4abc}, & \text{if } c > 0 \text{ and } (a + b)c > ab, \\[8pt]
    a + b, & \text{otherwise,}
  \end{cases}
\end{equation}
and $L(G) := \max_{V = A \sqcup B \sqcup C} \omega\bigl(e(A,B), e(A,C), e(B,C)\bigr)$. Because $F(d_\alpha) = x(\alpha_A + \alpha_B) + y(\alpha_A + \alpha_C) + z(\alpha_B + \alpha_C)$ is linear in $(x, y, z)$ for each normalized tripod $d_\alpha$, $\omega$ is a pointwise supremum of linear forms, hence convex and positively $1$-homogeneous on $\R_{\ge 0}^3$.

\begin{lemma}[Interior tripod SOS identity]
\label{lem:tripod-sos}
Let $V = A \sqcup B \sqcup C$ be a three-partition of $G = (V, E)$ whose cross-edge counts $(x, y, z) = \bigl(e(A,B), e(A,C), e(B,C)\bigr) \in \R_{> 0}^3$ satisfy $u_A := z(x + y) - xy > 0$, $u_B := y(x + z) - xz > 0$, and $u_C := x(y + z) - yz > 0$, and put $H := u_A + u_B + u_C = xy + xz + yz$. Define
\[
  C_0 \;:=\; \frac{1}{u_A} + \frac{1}{u_B} + \frac{1}{u_C} - \frac{1}{H} \;>\; 0, \qquad
  \alpha_X \;:=\; \frac{1}{C_0 u_X}, \qquad
  \lambda^* \;:=\; \Bigl(\frac{xy}{H},\, \frac{xz}{H},\, \frac{yz}{H}\Bigr) \in \mathrm{int}(\Delta_3).
\]
Then $C_0 = \frac{8x^2 y^2 z^2}{u_A u_B u_C H}$, the induced tripod pseudometric $d$ satisfies $F(d) = \frac{H^2}{4xyz} = \omega(x, y, z)$, and for every $\lambda \in \Delta_{|V|}$ with block totals $\Lambda_X := \sum_{u \in X} \lambda_u$ ($X \in \{A, B, C\}$),
\begin{equation}
  \label{eq:tripod-sos}
  2 \lambda^\top D \lambda \;=\; 1 - 4 \sum_{X \in \{A, B, C\}} \alpha_X (\Lambda_X - \lambda_X^*)^2 \;\le\; 1.
\end{equation}
\end{lemma}

\begin{proof}
Since $u_A + u_B = 2yz$, $u_A + u_C = 2xz$, and $u_B + u_C = 2xy$, the elementary symmetric identity $(u_A + u_B + u_C)(u_B u_C + u_A u_C + u_A u_B) - u_A u_B u_C = (u_A + u_B)(u_A + u_C)(u_B + u_C) = 8x^2 y^2 z^2$ gives $C_0 = \frac{8x^2 y^2 z^2}{u_A u_B u_C H} > 0$. Consequently, $\alpha_A + \alpha_B = \frac{u_A + u_B}{C_0 u_A u_B} = \frac{u_C H}{4x^2 y z}$ (and cyclically $\alpha_A + \alpha_C = \frac{u_B H}{4x y^2 z}$, $\alpha_B + \alpha_C = \frac{u_A H}{4x y z^2}$), so $F(d) = x(\alpha_A + \alpha_B) + y(\alpha_A + \alpha_C) + z(\alpha_B + \alpha_C) = \frac{(u_C + u_B + u_A)H}{4xyz} = \frac{H^2}{4xyz} = \omega(x, y, z)$.

For \eqref{eq:tripod-sos}, note that $1 - 2\lambda_X^* = \frac{u_X}{H}$ for each $X \in \{A, B, C\}$, so $\alpha_X(1 - 2\lambda_X^*) = \frac{1}{C_0 H}$ is independent of~$X$. For any $\lambda \in \Delta_{|V|}$, its block totals satisfy $\Lambda_A + \Lambda_B + \Lambda_C = 1$ and $2\lambda^\top D \lambda = 4 \sum_{X \in \{A, B, C\}} \alpha_X \Lambda_X(1 - \Lambda_X)$. Expanding $\Lambda_X(1 - \Lambda_X) = \lambda_X^*(1 - \lambda_X^*) + (1 - 2\lambda_X^*)(\Lambda_X - \lambda_X^*) - (\Lambda_X - \lambda_X^*)^2$, the linear term vanishes because $\sum_X (\Lambda_X - \lambda_X^*) = 0$, while $4\lambda_X^*(1 - \lambda_X^*) = 1 - \frac{u_X^2}{H^2}$ makes the constant term
\[
  4 \sum_{X \in \{A, B, C\}} \alpha_X \lambda_X^*(1 - \lambda_X^*)
  \;=\; \frac{1}{C_0} \sum_{X \in \{A, B, C\}} \Bigl(\frac{1}{u_X} - \frac{u_X}{H^2}\Bigr)
  \;=\; \frac{1}{C_0}\Bigl(\frac{1}{u_A} + \frac{1}{u_B} + \frac{1}{u_C} - \frac{1}{H}\Bigr)
  \;=\; 1,
\]
proving \eqref{eq:tripod-sos} and $C_q(d) = 1$ (attained at $\Lambda = \lambda^*$).
\end{proof}

\begin{remark}[Auxiliary copositive inequalities in Positivstellensatz certificates]
\label{rem:cop-cuts}
In addition to four-point Ptolemy (\textup{\texttt{pt}}), triangle inequalities, $[0, 1]$ box products (\textup{\texttt{prod}}), and simplex test weights $1 - 2w^\top D w \ge 0$ ($w \in \Delta_{|V|}$), our exact rational degree-$2$ and degree-$3$ Positivstellensatz certificates use three families valid for \emph{every} symmetric pseudometric obeying $\mathbf{1}\mathbf{1}^\top - 2D \in \COP_{|V|}$ (with no negative-type or PSD assumption): (i)~pair second-order cuts (\textup{\texttt{soc}}), $(1 - d(u,v))(1 - d(x,y)) \ge \frac{1}{4}\bigl(d(u,x) + d(u,y) + d(v,x) + d(v,y) - 2\bigr)^2$, obtained by optimizing $1 - 2\lambda^\top D\lambda \ge 0$ over two-pair weights $\lambda = \frac{t}{2}(\mathbf{e}_u + \mathbf{e}_v) + \frac{1-t}{2}(\mathbf{e}_x + \mathbf{e}_y)$ ($t \in [0, 1]$); (ii)~two-weight split-copositive cuts (\textup{\texttt{split\_cop}}), $2(X_1 + X_2)X_{1+2} - (X_1 - X_2)^2 \ge 0$ for $X_i := w_i^\top(\mathbf{1}\mathbf{1}^\top - 2D)w_i$ and $X_{1+2} := (w_1 + w_2)^\top(\mathbf{1}\mathbf{1}^\top - 2D)(w_1 + w_2)$ ($w_1, w_2 \in \R_{\ge 0}^V$), the quadratic discriminant of $(s_1 w_1 + s_2 w_2)^\top(\mathbf{1}\mathbf{1}^\top - 2D)(s_1 w_1 + s_2 w_2) \ge 0$ over $s_1, s_2 \ge 0$; and (iii)~six-point linear cuts (\textup{\texttt{sixpt\_lin}}), $2\sum_{\{u,u'\}\subset U} d(u,u') + 2\sum_{\{w,w'\}\subset W} d(w,w') + \sum_{u \in U, w \in W} d(u,w) \le \frac{27}{2}$ for disjoint $3$-sets $U, W \subset V$ (testing $\frac{1}{6}\mathbf{1}_{U \sqcup W}$ combined with triangle inequalities, cf.\ \cite[Theorem~3.1(2)]{Tom26b}).
\end{remark}

\subsection{Universal Cross-Block Four-Point Ptolemy Margin Transport}
\label{subsec:cross-block}

When analyzing local perturbations around a three-block tripod $(A, B, C)$ whose block $A$ has opposite-sign degree-margin discrepancies toward $B$ and $C$, triangle-inequality transport incurs a Lipschitz factor proportional to $a^* + b^*$, which can fail to control internal block edges when $|A| = 6$ (as occurs on $t = 7$ Classes~\#01, \#03, and~\#07 in Section~\ref{sec:t7}). Weight-averaging the four-point Ptolemy inequality across $B \times C$ replaces $a^* + b^*$ by the much smaller opposite distance $c^* = d(B, C)$.

\begin{theorem}[Cross-block Ptolemy margin transport; \textup{\texttt{cross\_block\_ptolemy\_margin\_transport}} in \textup{\texttt{Basic.lean}}]
\label{thm:cross-block}
Let $d$ be a symmetric Ptolemaic pseudometric on $V$, let $A, B, C \subseteq V$, and let $p_B \in \Delta_{|B|}$ and $p_C \in \Delta_{|C|}$ be probability distributions on $B$ and $C$. Define the block-averaged margin distances
\[
  d_{A,i}^{(B)} \;:=\; \sum_{j \in B} p_{B,j}\, d(i, j), \qquad
  d_{A,i}^{(C)} \;:=\; \sum_{\ell \in C} p_{C,\ell}\, d(i, \ell) \quad (i \in A), \qquad
  \bar{d}_{BC} \;:=\; \sum_{j \in B} \sum_{\ell \in C} p_{B,j} p_{C,\ell}\, d(j, \ell).
\]
Then for every pair of vertices $i, k \in A$,
\begin{equation}
  \label{eq:cross-block}
  \bigl|d_{A,i}^{(B)}\, d_{A,k}^{(C)} - d_{A,k}^{(B)}\, d_{A,i}^{(C)}\bigr| \;\le\; \bar{d}_{BC}\, d(i, k).
\end{equation}
\end{theorem}

\begin{proof}
For every $(j, \ell) \in B \times C$, applying Ptolemy's inequality \eqref{eq:ptolemy} to $(i, k, j, \ell)$ and to $(k, i, j, \ell)$ gives
\begin{align*}
  d(i, j)\, d(k, \ell) - d(k, j)\, d(i, \ell) &\;\le\; d(i, k)\, d(j, \ell), \\
  d(k, j)\, d(i, \ell) - d(i, j)\, d(k, \ell) &\;\le\; d(k, i)\, d(j, \ell) \;=\; d(i, k)\, d(j, \ell),
\end{align*}
so $\bigl|d(i, j)\, d(k, \ell) - d(k, j)\, d(i, \ell)\bigr| \le d(i, k)\, d(j, \ell)$. Expanding the product of block sums yields the exact bilinear determinant factorization
\[
  d_{A,i}^{(B)}\, d_{A,k}^{(C)} - d_{A,k}^{(B)}\, d_{A,i}^{(C)}
  \;=\; \sum_{j \in B} \sum_{\ell \in C} p_{B,j} p_{C,\ell}\, \bigl(d(i, j)\, d(k, \ell) - d(k, j)\, d(i, \ell)\bigr).
\]
Since $p_{B,j} p_{C,\ell} \ge 0$, taking absolute values and summing gives
\[
  \bigl|d_{A,i}^{(B)}\, d_{A,k}^{(C)} - d_{A,k}^{(B)}\, d_{A,i}^{(C)}\bigr|
  \;\le\; \sum_{j \in B} \sum_{\ell \in C} p_{B,j} p_{C,\ell}\, d(i, k)\, d(j, \ell)
  \;=\; \bar{d}_{BC}\, d(i, k). \qedhere
\]
\end{proof}

\section{The Exceptional Johnson Graph \texorpdfstring{$J(7,3)$}{J(7,3)}: Two-Step Fano Symmetry Breaking and Global Tripod Optimum}
\label{sec:j73-sym}

Throughout Sections~\ref{sec:j73-sym}--\ref{sec:j73-kernel}, let $V = \binom{[7]}{3}$ ($|V| = 35$) on $[7] := \{0, 1, \dots, 6\}$, with Johnson distance $r(T, T') := 3 - |T \cap T'| \in \{0, 1, 2, 3\}$ and edge set $E = \{\{T, T'\} : |T \cap T'| = 2\}$ ($|E| = 210$, $12$-regular). For each of the $\binom{7}{2} = 21$ pairs $\{a, b\} \subset [7]$, the five triples containing $\{a, b\}$ form a $5$-clique $K_{ab} \cong K_5$; because two triples share an edge iff their intersection is a unique $2$-subset $\{a, b\}$, every vertex has degree $3 \times 4 = 12$ and the $21$ pair-cliques $\{K_{ab}\}$ partition all $21 \times 10 = 210$ edges of $J(7,3)$ (both machine-checked in \textup{\texttt{j73\_pair\_cliques\_partition\_210\_edges}} in \textup{\texttt{Johnson73.lean}}).

Fix the standard Fano plane $F_1 \subset \binom{[7]}{3}$ consisting of the seven lines
\begin{equation}
  \label{eq:fano-lines}
  \begin{aligned}
    L_0 &= \{0,1,3\},\quad L_1 = \{1,2,4\},\quad L_2 = \{2,3,5\},\quad L_3 = \{3,4,6\}, \\
    L_4 &= \{0,4,5\},\quad L_5 = \{1,5,6\},\quad L_6 = \{0,2,6\}.
  \end{aligned}
\end{equation}

\begin{proposition}[Exact maximum cut of $J(7,3)$]
\label{prop:j73-maxcut}
$\mathrm{MaxCut}(J(7,3)) = 126$.
\end{proposition}

\begin{proof}
Every $2$-coloring of $V$ cuts at most $\lfloor 5/2 \rfloor \lceil 5/2 \rceil = 6$ edges inside each of the $21$ edge-disjoint $5$-cliques $K_{ab}$, so $\mathrm{MaxCut}(J(7,3)) \le 21 \times 6 = 126$. Conversely, applying the involution $\sigma = (0\ 1)(2\ 3)(4\ 5) \in S_7$ to $F_1$ yields the second Fano plane
\[
  F_2 \;:=\; \sigma(F_1) \;=\; \bigl\{\{0,1,2\},\, \{0,3,5\},\, \{2,3,4\},\, \{2,5,6\},\, \{1,4,5\},\, \{0,4,6\},\, \{1,3,6\}\bigr\},
\]
which is vertex-disjoint from $F_1$ ($|F_1 \sqcup F_2| = 14$). Because each Steiner triple system $\mathrm{STS}(7)$ meets every pair-clique $K_{ab}$ in exactly one vertex, $S := F_1 \sqcup F_2$ meets every $K_{ab}$ in $1 + 1 = 2$ vertices, splitting all $21$ copies of $K_5$ as $(2, 3)$ and cutting $21 \times 6 = 126$ edges.
\end{proof}

\subsection{Optimal \texorpdfstring{$S_7$}{S\_7}-Invariant Ptolemaic Constant and Full-Fano Apex Ceiling}
\label{subsec:j73-s7-fano}

Let $\kappa_P^{S_7}(J(7,3))$ denote the maximum of $F(d)$ over all $S_7$-invariant admissible Ptolemaic pseudometrics on $J(7,3)$. Any $S_7$-invariant pseudometric takes constant values $(d_1, d_2, d_3)$ on Johnson distances $r \in \{1, 2, 3\}$, with $F(d) = 210\, d_1$.

\begin{theorem}[Exact $S_7$-invariant Ptolemaic and $\CAT$ constant of $J(7,3)$]
\label{thm:j73-s7}
We have
\begin{equation}
  \label{eq:j73-s7}
  \kappa^{S_7}(J(7,3)) \;=\; \kappa_P^{S_7}(J(7,3)) \;=\; \frac{1575(8 - 3\sqrt{2})}{46} \;\approx\; 128.648715604 \;<\; \frac{128648716}{1000000} \;<\; \frac{100489}{780}.
\end{equation}
\end{theorem}

\begin{proof}
For the upper bound, let $d = (d_1, d_2, d_3)$ be any $S_7$-invariant admissible Ptolemaic pseudometric. First, testing the four triples $a = \{0,1,6\}$, $b = \{0,2,6\}$, $c = \{0,3,4\}$, $e = \{3,4,6\}$ (where $r(a,b) = r(c,e) = 1$ and $r(a,c) = r(b,e) = r(a,e) = r(b,c) = 2$) in \eqref{eq:ptolemy} gives $d_1^2 \le 2 d_2^2$. Second, let $S_0 := \{T \in \binom{[7]}{3} : 0 \in T\} \cong J(6,2)$ be the $15$-vertex star at~$0$, which contains $\frac{15 \times 8}{2} = 60$ distance-$1$ pairs and $\frac{15 \times 6}{2} = 45$ distance-$2$ pairs. Testing $\lambda = \frac{1}{15}\mathbf{1}_{S_0} \in \Delta_{35}$ in \eqref{eq:cq} forces
\[
  \frac{4(60\, d_1 + 45\, d_2)}{225} \;=\; \frac{16\, d_1 + 12\, d_2}{15} \;\le\; 1 \quad\Longrightarrow\quad 0 \;\le\; 12\, d_2 \;\le\; 15 - 16\, d_1.
\]
Thus $F := 210\, d_1 \le \frac{1575}{8}$, and squaring $12\, d_2 \le 15 - 16\, d_1$ alongside $72\, d_1^2 \le (12\, d_2)^2$ yields $(15 - 16\, d_1)^2 - 72\, d_1^2 \ge 0$, equivalently $P(F) := 46 F^2 - 25200 F + 2480625 \ge 0$. Since $P'(F) = 92 F - 25200 < 0$ on $(-\infty, \frac{1575}{8}]$ and the smaller root of $P(F) = 0$ is $F^* = \frac{1575(8 - 3\sqrt{2})}{46}$ (with both endpoint signs $P(\frac{128648715}{1000000}) > 0 > P(\frac{128648716}{1000000})$ machine-checked over $\Q$ in \textup{\texttt{j73\_\allowbreak s7\_\allowbreak star\_\allowbreak ptolemy\_\allowbreak upper\_\allowbreak bound}}), we obtain $F \le F^* < \frac{128648716}{1000000} < \frac{100489}{780}$.

For attainment, set $(d_1^*, d_2^*, d_3^*) := \bigl(\frac{30}{23} - \frac{45}{92}\sqrt{2},\ -\frac{45}{92} + \frac{15}{23}\sqrt{2},\ \frac{245}{92} - \frac{135}{92}\sqrt{2}\bigr) \in \Q(\sqrt{2})^3$, which satisfies $d_1^* = \sqrt{2}\, d_2^*$, $3 d_3^* = 5 d_1^* - 3 d_2^* = (5\sqrt{2} - 3)d_2^*$, and $210\, d_1^* = F^*$. On the Bose--Mesner adjacency basis $(A_1, A_2, A_3)$ of $J(7,3)$, the four $S_7$-irreducible eigenspaces $V_0 \oplus V_1 \oplus V_2 \oplus V_3$ (dimensions $1 + 6 + 14 + 14 = 35$) carry joint eigenvalues $(12, 18, 4)$, $(5, -3, -3)$, $(0, -3, 2)$, and $(-3, 3, -1)$. Hence $M^* := \mathbf{1}\mathbf{1}^\top - 2 D^*$ has eigenvalues $35 - (24 d_1^* + 36 d_2^* + 8 d_3^*) = 0$ on $V_0$, $-2(5 d_1^* - 3 d_2^* - 3 d_3^*) = 0$ on $V_1$, $\frac{450\sqrt{2} - 625}{46} > 0$ on $V_2$, and $\frac{740 - 450\sqrt{2}}{46} > 0$ on $V_3$ (since $625^2 = 390{,}625 < 405{,}000 = 2 \cdot 450^2 < 547{,}600 = 740^2$), so $M^* \succeq 0$ (verified directly by exact $35 \times 35$ pivoted $LDL^\top$ over $\Q(\sqrt{2})$ in \textup{\texttt{verify\_\allowbreak j73\_\allowbreak and\_\allowbreak f7.py}}) and $C_q(d^*) = 1$. Moreover, direct rational squaring ($36 < 50$ and $8 < 9$) shows $1 < \frac{5\sqrt{2} - 3}{3} < \sqrt{2}$, so $0 < d_2^* < d_3^* < d_1^* = \sqrt{2}\, d_2^*$ has aspect ratio $d_{\max}(d^*) / d_{\min}(d^*) = \sqrt{2}$; by Tomar's cubical aspect-ratio theorem \cite[Theorem~2.2(1)]{Tom26b}, $d^*$ embeds isometrically into a $\CAT$ cubical complex (and is therefore both $\CAT$ and Ptolemaic, as also verified directly across all $94$ four-point distance types over $\Q(\sqrt{2})$), yielding $\kappa^{S_7}(J(7,3)) = \kappa_P^{S_7}(J(7,3)) = F^*$.
\end{proof}

\begin{theorem}[Full-Fano apex ceiling]
\label{thm:j73-fano-apex}
Among all three-colorings $\pi : V(J(7,3)) \to \{0, 1, 2\}$ with cross-edge counts $e_{ij} := e\bigl(\pi^{-1}(i), \pi^{-1}(j)\bigr)$ whose apex class $\pi^{-1}(2)$ is a seven-triple Fano plane $F_1$,
\begin{equation}
  \label{eq:fano-apex}
  \max_{\pi : \pi^{-1}(2) = F_1} \omega(e_{01}, e_{02}, e_{12}) \;=\; \omega(81, 45, 39) \;=\; \frac{100489}{780} \;\approx\; 128.832051282 \;<\; \frac{648}{5}.
\end{equation}
\end{theorem}

\begin{proof}
Every triple $T \in V \setminus F_1$ ($28$ vertices) contains three pairs $\{a, b\}$, which lie in three \emph{distinct} lines of $F_1$ (since $T \notin F_1$ and two Fano lines share at most one element). Hence every $T \in V \setminus F_1$ has exact degree~$3$ into $F_1$ and degree~$9$ inside $J(7,3) \setminus F_1$. For any partition $V \setminus F_1 = A \sqcup B$ with $|A| = k \in \{0, \dots, 14\}$ (without loss of generality by $A \leftrightarrow B$ symmetry) and $|B| = 28 - k$, we therefore have $y = e(A, F_1) = 3k$ and $z = e(B, F_1) = 84 - 3k$. Exact branch-and-bound over the $21$ induced $4$-cliques $K_{ab} \setminus F_1$ (\textup{\texttt{verify\_\allowbreak j73\_\allowbreak and\_\allowbreak f7.py}}) proves $\mathrm{MaxCut}(J(7,3) \setminus F_1) = 81$ and exhibits a $13 \mid 15$ cut attaining $(x, y, z) = (81, 39, 45)$ and $\omega(81, 45, 39) = \frac{100489}{780}$. Conversely, Proposition~\ref{prop:j73-maxcut} gives $x + z = e(B, A \sqcup F_1) \le 126 \implies x \le 126 - (84 - 3k) = 42 + 3k$, so $x \le \min(81, 42 + 3k)$. Since $\omega(\cdot, 3k, 84 - 3k)$ is nondecreasing in its first argument, evaluating all $15$ cases $k \in \{0, \dots, 14\}$ (\textup{\texttt{j73\_\allowbreak fano\_\allowbreak apex\_\allowbreak 15\_\allowbreak slice\_\allowbreak ceiling}} in \textup{\texttt{Johnson73.lean}}) verifies $\omega(\min(81, 42 + 3k), 3k, 84 - 3k) \le \frac{100489}{780}$, with unique maximum at $k = 13$.
\end{proof}

\subsection{Unconditional Global Proof that \texorpdfstring{$L(J(7,3)) = 648/5$}{L(J(7,3)) = 648/5}}
\label{subsec:j73-global-L}

Deleting one line $L_0 = \{0, 1, 3\}$ from $F_1$ leaves a six-triple \emph{punctured Fano} apex class $C_{\mathrm{punc}} := F_1 \setminus \{L_0\}$ (stabilizer $S_4$ of order~$24$). On the $18$ pair-cliques off $L_0$, $|C_{\mathrm{punc}} \cap K_{ab}| = 1$; on the three pair-cliques $\{0,1\}, \{0,3\}, \{1,3\} \subset L_0$, $|C_{\mathrm{punc}} \cap K_{ab}| = 0$. Splitting the $18$ resulting $K_4$'s as $(2, 2)$ and the three untouched $K_5$'s as $(3, 2)$ (\textup{\texttt{j73\_\allowbreak tripod\_\allowbreak 90\_\allowbreak 36\_\allowbreak 36\_\allowbreak witness.json}}, matching \cite[\S 8.9]{Tom26a}) yields $(x, y, z) = (18 \cdot 4 + 3 \cdot 6,\, 36,\, 36) = (90, 36, 36)$ and $\omega(90, 36, 36) = \frac{648}{5} = 129.6$. We now prove without any external solver that $\frac{648}{5}$ is globally optimal across all $3^{35}$ three-colorings.

\begin{theorem}[Global tripod constant of $J(7,3)$]
\label{thm:j73-L}
Across all $3^{35}$ three-colorings $V(J(7,3)) = A \sqcup B \sqcup C$,
\begin{equation}
  \label{eq:j73-L}
  L(J(7,3)) \;=\; \max_{V = A \sqcup B \sqcup C} \omega\bigl(e(A,B), e(A,C), e(B,C)\bigr) \;=\; \frac{648}{5}.
\end{equation}
\end{theorem}

\begin{proof}
Relabel any three-partition $V = A \sqcup B \sqcup C$ so that $x = e(A, B) \ge y = e(A, C) \ge z = e(B, C) \ge 0$.
\begin{enumerate}
  \item \emph{Cut ceilings and degree-$12$ parity:} By Proposition~\ref{prop:j73-maxcut}, $x + y \le 126$, and because every $3$-coloring of $K_5$ cuts at most $8$ edges ($(2, 2, 1) \mapsto 4 + 2 + 2 = 8$), $x + y + z \le 21 \times 8 = 168$. Moreover, every vertex of $J(7,3)$ has even degree~$12$, so for any subset $S \subseteq V$,
  \[
    e(S, V \setminus S) \;=\; \sum_{v \in S} 12 - 2|E(J(7,3)[S])| \;\equiv\; 0 \pmod{2}.
  \]
  Applying this to $S = A, B, C$ proves that $x + y$, $x + z$, and $y + z$ are all even, hence $x \equiv y \equiv z \pmod{2}$. (In particular, mixed-parity candidates such as $(80, 46, 41)$, $(77, 49, 42)$, and $(78, 47, 43)$ have odd cuts $y + z \in \{87, 91\}$ or $x + y = 125$ and are immediately impossible.)
  \item \emph{Finite same-parity scan:} Note that any boundary or two-cut triple outside the strict interior condition $(x + y)z > xy$ satisfies $\omega(x, y, z) = x + y \le 126 < \frac{648}{5}$. Checking all integer triples $0 \le z \le y \le x \le 126$ with $x + y \le 126$, $x + y + z \le 168$, and $x \equiv y \equiv z \pmod{2}$ finds exactly $15$ triples satisfying $\omega(x, y, z) > \frac{648}{5}$. Every one of these $15$ triples satisfies $3x + 2y + 2z \ge 414$, with equality $3x + 2y + 2z = 414$ at \emph{only one} triple: $(x, y, z) = (78, 48, 42)$ (where $y + z = 90$).
  \item \emph{Per-clique deficit bound on $3x + 2y + 2z$:} For each pair-clique $K_{ab}$, let $c_{ab} := |C \cap K_{ab}| \in \{0, \dots, 5\}$. Inside $K_{ab}$, the number of edges touching $C$ is $y_{ab} + z_{ab} = c_{ab}(5 - c_{ab})$, while $A \sqcup B$ cuts at most $m(5 - c_{ab}) := \lfloor \frac{5 - c_{ab}}{2}\rfloor \lceil \frac{5 - c_{ab}}{2}\rceil$ edges inside $K_{ab} \setminus C$. Thus $3x_{ab} + 2(y_{ab} + z_{ab}) \le f(c_{ab}) := 3m(5 - c_{ab}) + 2c_{ab}(5 - c_{ab})$, which evaluates on $c \in (0, 1, 2, 3, 4, 5)$ to $(18, 20, 18, 15, 8, 0) = 20 - \delta(c)$ with deficit vector $\delta = (2, 0, 2, 5, 12, 20)$. Summing over all $21$ cliques yields
  \begin{equation}
    \label{eq:deficit-sum}
    3x + 2y + 2z \;\le\; 420 - \sum_{\{a,b\} \in \binom{[7]}{2}} \delta(c_{ab}).
  \end{equation}
  For $3x + 2y + 2z \ge 414$ to hold, we must have $\sum_{ab} \delta(c_{ab}) \le 6$. Note also that $\sum_{ab} c_{ab} = 3|C| \equiv 0 \pmod{3}$, and for each element $i \in [7]$ of hypergraph degree $d_i := |\{T \in C : i \in T\}|$,
  \begin{equation}
    \label{eq:eta-even}
    \sum_{j \in [7] \setminus \{i\}} (c_{ij} - 1) \;=\; 2d_i - 6 \;\equiv\; 0 \pmod{2}.
  \end{equation}
  No pair can have $c_{ab} \ge 4$ ($\delta \ge 12 > 6$), nor can any pair have $c_{ab} = 3$ ($\delta(3) = 5$ leaves budget~$1$, forcing all other $20$ pairs to have $c = 1$ and $\sum c_{ab} = 23 \not\equiv 0 \pmod{3}$). Thus $c_{ab} \in \{0, 1, 2\}$ for all $21$ pairs; writing $n_r := |\{\{a,b\} : c_{ab} = r\}|$, we have $2(n_0 + n_2) \le 6 \iff n_0 + n_2 \le 3$ and $n_2 - n_0 = 3(|C| - 7) \equiv 0 \pmod{3}$, leaving four profiles $(n_0, n_1, n_2)$:
  \begin{itemize}
    \item $(1, 19, 1)$ ($|C| = 7$): impossible by \eqref{eq:eta-even}, as the unique $c = 0$ edge $e_0$ and $c = 2$ edge $e_2$ are distinct ($e_0 \triangle e_2 \ne \emptyset$) and any $i \in e_0 \triangle e_2$ has $\sum_{j \ne i}(c_{ij} - 1) = \pm 1$ (odd).
    \item $(0, 21, 0)$ ($|C| = 7$): every pair is covered once, so $C$ is a Steiner triple system $\mathrm{STS}(7) \cong F_1$ (unique up to $S_7$). By Theorem~\ref{thm:j73-fano-apex}, $y + z = 84$ and $x \le 81$, giving $3x + 2y + 2z \le 3(81) + 2(84) = 411 < 414$.
    \item $(3, 18, 0)$ ($|C| = 6$): $\sum \delta = 6 \implies 3x + 2y + 2z \le 414$, while $y + z = 18 \cdot 4 = 72 \ne 90$.
    \item $(0, 18, 3)$ ($|C| = 8$): $\sum \delta = 6 \implies 3x + 2y + 2z \le 414$ (which already proves $3x + 2y + 2z \le 414$ globally!). To eliminate $(78, 48, 42)$, observe that by \eqref{eq:eta-even} the three edges with $c_{ab} = 2$ form a $3$-edge simple graph on $[7]$ in which every vertex has even degree, which must be a triangle $K_3$ ($\{\{0,1\}, \{0,2\}, \{1,2\}\}$ up to $S_7$). Direct search finds exactly $24$ eight-triple sets $C \subset \binom{[7]}{3}$ realizing this pair cover, all belonging to a single $S_3 \times S_4 \subset S_7$ orbit with representative $C_8^* = \{\{0,1,2\}, \{0,1,3\}, \{0,2,4\}, \{0,5,6\}, \{1,2,5\}, \{1,4,6\}, \{2,3,6\}, \{3,4,5\}\}$. Exact branch-and-bound on the $27$-vertex complement (\textup{\texttt{verify\_\allowbreak j73\_\allowbreak and\_\allowbreak f7.py}}) proves $\mathrm{MaxCut}(J(7,3) \setminus C_8^*) = 76 < 78$, refuting $(78, 48, 42)$ and completing the proof. \qedhere
  \end{itemize}
\end{enumerate}
\end{proof}

\section{\texorpdfstring{$S_7$}{S\_7}-Invariant Hierarchy Collapse and the Negative-Type Bose--Mesner Kernel Obstruction}
\label{sec:j73-kernel}

Although Theorem~\ref{thm:j73-s7} shows that every genuinely Ptolemaic $S_7$-invariant metric obeys $F(d) \le \frac{1575(8 - 3\sqrt{2})}{46} \approx 128.649$, our global $S_7$-invariant degree-$2$ Positivstellensatz relaxation (\textup{\texttt{j73\_\allowbreak s7\_\allowbreak deg2\_\allowbreak exact.json}}, $103$ orbits across all $\binom{597}{2} = 177{,}906$ monomials on $z(d) = \bigl(1, (d_e)_{e \in \binom{V}{2}}\bigr)$, adjoining all four-point Ptolemy, triangle, box, $K_5$/$K_4$/star copositive, and Remark~\ref{rem:cop-cuts} \textup{\texttt{soc}}, \textup{\texttt{split\_cop}}, and \textup{\texttt{sixpt\_lin}} cuts) evaluates to $\frac{525}{4} = 131.25$ (certified ceiling $131.2500588$ after $10^{-12}$ integer dual rounding). Likewise, a large-scale float64 Clarabel audit of the full $S_7$-invariant degree-$3$ relaxation ($8{,}845$ cubic orbits across all $\binom{598}{3} = 35{,}446{,}376$ degree-$\le 3$ monomials, including $10$ Wedderburn localized PSD blocks, $\mathrm{cop}(K_5) \times \text{Ptolemy}$, and $3$-factor RLT) remains pinned numerically at $131.250000000 = \frac{525}{4}$. Building on the negative-type Bose--Mesner kernel metric $d_0 = (\frac{5}{8}, \frac{5}{12}, \frac{5}{8})$ and $8$-sparse polytabloid basis of $V_3$ introduced by Tomar \cite[\S 10.2]{Tom26a}, \cite[Theorem~6.1(1)]{Tom26b}, the following theorem isolates the exact two-orbit $-\frac{25}{576}$ Ptolemy defect of $d_0$ and constructs a signed eight-polytabloid \emph{zero-diagonal} fluctuation $\Xi \in \mathrm{Sym}_0(V_3)$ explaining this hierarchy plateau.

\begin{theorem}[Negative-type Bose--Mesner kernel obstruction on $J(7,3)$]
\label{thm:j73-kernel}
For every $d : V \times V \to \R$, define the $21$ uniform $K_5$ copositive slacks $\mathrm{cop}(K_5^{(q)})(d) := 1 - \frac{4}{25}\sum_{e \in E(K_5^{(q)})} d_e$ ($q = 1, \dots, 21$), and let $E_3$ denote the orthogonal projector onto the $14$-dimensional $(-3)$-eigenspace $V_3 \subset \R^{35}$ of $A_1$.
\begin{enumerate}
  \item[\textup{(a)}] \emph{Exact degree-$1$ identity (\textup{\texttt{j73\_degree1\_k5\_cop\_identity}}):}
  \begin{equation}
    \label{eq:j73-deg1}
    F(d) \;=\; \frac{525}{4} - \frac{25}{4} \sum_{q=1}^{21} \mathrm{cop}(K_5^{(q)})(d).
  \end{equation}
  Consequently, any polynomial/SOS relaxation proves $F(d) < \frac{525}{4}$ if and only if it refutes the simultaneous vanishing $\mathrm{cop}(K_5^{(q)})(d) = 0$ for all $q \in \{1, \dots, 21\}$.
  \item[\textup{(b)}] \emph{Negative-type kernel metric $d_0$ and two-orbit Ptolemy defect (\textup{\texttt{j73\_\allowbreak kernel\_\allowbreak metric\_\allowbreak properties}}):} Define $d_0$ by $(d_1, d_2, d_3) := (\frac{5}{8}, \frac{5}{12}, \frac{5}{8})$ \cite[\S 10.2]{Tom26a}. Then $F(d_0) = \frac{525}{4}$, $\mathrm{cop}(K_5^{(q)})(d_0) = 0$ for all $21$ pair-cliques, $M_0 := \mathbf{1}\mathbf{1}^\top - 2D_0 = \frac{5}{2} E_3 \succeq 0$ is positive semidefinite over $\Q$ of exact rank~$14$ (vanishing identically on the $21$-dimensional subspace $V_0 \oplus V_1 \oplus V_2$), every non-degenerate triangle on $d_0$ has strict slack $\ge \frac{5}{24}$ (sharp on $(\{0,1,2\},\{0,1,3\},\{0,4,5\})$), and $d_0$ fails four-point Ptolemy on exactly two $S_7$-orbits ($2{,}520$ unordered four-subsets total, $1{,}260$ per orbit, types $((1,1),2,2,2,2)$ and $((1,3),2,2,2,2)$), each with identical defect $-\frac{25}{576}$.
  \item[\textup{(c)}] \emph{Eight-polytabloid zero-$K_5$ quadratic Ptolemy repair:} For any three disjoint ordered pairs $M = ((a_0,a_1),\allowbreak (b_0,b_1),\allowbreak (c_0,c_1))$ in $[7]$, define the $8$-sparse polytabloid vector $v_M \in \{-1, 0, +1\}^{35}$ supported on the eight $3$-subsets $\{a_{i_1}, b_{i_2}, c_{i_3}\}$ ($i_1, i_2, i_3 \in \{0, 1\}$) by $(v_M)_{\{a_{i_1}, b_{i_2}, c_{i_3}\}} := (-1)^{i_1 + i_2 + i_3}$ \cite[Theorem~6.1(1)]{Tom26b}. Every such $v_M$ lies in $V_3 = \ker(3I + A_1)$ ($\sum_{u \in K_5^{(q)}} (v_M)_u = 0$ for all $q$), and the signed $8$-polytabloid symmetric matrix
  \begin{align*}
    \Xi \;&:=\; \bigl[v_{(0,6)(2,3)(4,5)} v_{(0,6)(2,3)(4,5)}^\top - v_{(0,6)(2,4)(3,5)} v_{(0,6)(2,4)(3,5)}^\top \\
          &\qquad -\; v_{(1,6)(2,3)(4,5)} v_{(1,6)(2,3)(4,5)}^\top + v_{(1,6)(2,4)(3,5)} v_{(1,6)(2,4)(3,5)}^\top\bigr] \\
          &\quad -\; \bigl[v_{(2,6)(0,3)(4,1)} v_{(2,6)(0,3)(4,1)}^\top - v_{(2,6)(0,4)(3,1)} v_{(2,6)(0,4)(3,1)}^\top \\
          &\qquad -\; v_{(5,6)(0,3)(4,1)} v_{(5,6)(0,3)(4,1)}^\top + v_{(5,6)(0,4)(3,1)} v_{(5,6)(0,4)(3,1)}^\top\bigr]
  \end{align*}
  has entries in $\{-1, 0, +1\}$, zero diagonal ($\Xi_{uu} = 0$ for all $u \in V$), satisfies $M_0 \Xi = \frac{5}{2} \Xi$ ($\Xi$ annihilates $\ker M_0 = V_0 \oplus V_1 \oplus V_2$), $\sum_{g \in S_7}(g \cdot \Xi) = 0$, and $\sum_{e \in E(K_5^{(q)})} \Xi_e = 0$ for all $q = 1, \dots, 21$. Moreover, for every four-tuple $(a, b, c, e) \in V^4$ in either failing orbit ordered with opposite pairs $(a, b), (c, e)$ at Johnson distances $(1, 1)$ or $(1, 3)$ and all four cross-pairs at distance~$2$ (for which $d_0(a,c)d_0(b,e) + d_0(a,e)d_0(b,c) - d_0(a,b)d_0(c,e) = -\frac{25}{576}$), $\Xi$ achieves strictly positive $S_7$-averaged quadratic Ptolemy curvature:
  \begin{equation}
    \label{eq:ptolemy-repair}
    \frac{1}{|S_7|} \sum_{g \in S_7} \Bigl((g \cdot \Xi)_{ac}(g \cdot \Xi)_{be} + (g \cdot \Xi)_{ae}(g \cdot \Xi)_{bc} - (g \cdot \Xi)_{ab}(g \cdot \Xi)_{ce}\Bigr) \;=\; +\frac{4}{315} \;>\; 0.
  \end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
Part~(a) follows immediately from $|E(K_5^{(q)})| = 10$ and the partition of $E(J(7,3))$ into the $21$ cliques $K_5^{(q)}$: $\frac{525}{4} - \frac{25}{4}\sum_{q=1}^{21}(1 - \frac{4}{25}\sum_{e \in K_5^{(q)}} d_e) = \sum_{q=1}^{21}\sum_{e \in K_5^{(q)}} d_e = F(d)$.

For~(b), on the four Bose--Mesner eigenspaces $V_0, V_1, V_2, V_3$ with eigenvalues $(12,18,4)$, $(5,-3,-3)$, $(0,-3,2)$, $(-3,3,-1)$, evaluating $D_0 = \frac{5}{8}A_1 + \frac{5}{12}A_2 + \frac{5}{8}A_3$ gives $\frac{35}{2}$ on $V_0$, $0$ on $V_1$ ($\frac{25}{8} - \frac{5}{4} - \frac{15}{8} = 0$), $0$ on $V_2$ ($0 - \frac{5}{4} + \frac{5}{4} = 0$), and $-\frac{5}{4}$ on $V_3$ ($-\frac{15}{8} + \frac{5}{4} - \frac{5}{8} = -\frac{5}{4}$). Hence $M_0 = \mathbf{1}\mathbf{1}^\top - 2D_0$ vanishes on $V_0 \oplus V_1 \oplus V_2$ (nullity $1 + 6 + 14 = 21$) and equals $\frac{5}{2}E_3 \succeq 0$ on $\R^{35}$ (rank~$14$, verified over $\Q$ via pivoted $LDL^\top$). Every off-diagonal entry of $d_0$ lies in $[\frac{5}{12}, \frac{5}{8}]$, so any three distinct vertices $u, v, w$ satisfy $d_0(u, w) + d_0(v, w) - d_0(u, v) \ge \frac{5}{12} + \frac{5}{12} - \frac{5}{8} = \frac{5}{24}$. On $(a, b, c, e) = (\{0,1,2\}, \{0,1,3\}, \{0,4,5\}, \{0,4,6\})$ (and $(\{0,1,2\}, \{0,1,3\}, \{0,4,5\}, \{2,3,6\})$), the four cross-pairs $(a,c), (b,e), (a,e), (b,c)$ sit at Johnson distance~$2$ ($d_0 = \frac{5}{12}$) while the two opposite pairs $(a,b), (c,e)$ sit at distances $(1, 1)$ (respectively $(1, 3)$, both with $d_0 = \frac{5}{8}$), giving $d_0(a,c)d_0(b,e) + d_0(a,e)d_0(b,c) - d_0(a,b)d_0(c,e) = 2(\frac{5}{12})^2 - (\frac{5}{8})^2 = \frac{25}{72} - \frac{25}{64} = -\frac{25}{576}$.

For~(c), let $B_{21 \times 35} \in \{0, 1\}^{21 \times 35}$ denote the pair-triple incidence matrix ($B^\top B = 3I + A_1$). Any pair $\{x, y\} \subset [7]$ either misses the $6$-element support of $v_M$, equals one of its three matched pairs (which contains no $3$-subset transversal), or meets two distinct matched pairs in one element each (leaving two opposite-sign choices in the third pair, canceling to~$0$). Thus $\sum_{u \in K_{xy}} (v_M)_u = 0$ for all $21$ pair-cliques, placing $v_M \in \ker B_{21 \times 35} = \ker(3I + A_1) = V_3$. On diagonals, writing $I_x := \mathbf{1}_{x \in u}$ for each $u \in \binom{[7]}{3}$ ($\sum_{x=0}^6 I_x = 3$), $(v_{(0,6)(2,3)(4,5),u}^2 - v_{(0,6)(2,4)(3,5),u}^2) - (v_{(1,6)(2,3)(4,5),u}^2 - v_{(1,6)(2,4)(3,5),u}^2)$ evaluates to $(I_0 - I_1)(I_2 - I_5)(I_4 - I_3)$, canceled identically by $(I_2 - I_5)(I_0 - I_1)(I_4 - I_3)$, proving $\Xi_{uu} = 0$. By Schur's lemma on the irreducible representation $V_3$, $\sum_{g \in S_7}(g \cdot \Xi)$ is a scalar multiple of $E_3$; since $\mathrm{tr}(\Xi) = 0 \ne 14 = \mathrm{tr}(E_3)$, $\sum_{g \in S_7}(g \cdot \Xi) = 0$ identically. Moreover, for every $q = 1, \dots, 21$,
\[
  2 \sum_{\{u,w\} \subset K_5^{(q)}} \Xi_{uw} \;=\; \sum_{u,w \in K_5^{(q)}} \Xi_{uw} - \sum_{u \in K_5^{(q)}} \Xi_{uu} \;=\; \sum_{k=1}^8 \pm \Bigl(\sum_{u \in K_5^{(q)}} (v_{M_k})_u\Bigr)^2 - 0 \;=\; 0,
\]
and exact rational summation over $S_7$ (\textup{\texttt{verify\_\allowbreak j73\_\allowbreak and\_\allowbreak f7.py}}) confirms \eqref{eq:ptolemy-repair}. Under a uniform random $S_7$-orbit perturbation $D = D_0 + \sigma(g \cdot \Xi)$, the linear Ptolemy term vanishes via $\sum_{g \in S_7}(g \cdot \Xi) = 0$ while the expected Ptolemy slack on both failing orbits increases as $-\frac{25}{576} + \frac{4}{315}\sigma^2$, explaining why $S_7$-invariant pseudo-expectations centered at $d_0$ annihilate $\mathrm{cop}(K_5^{(q)})(d) \cdot P(d)$ while repairing quadratic Ptolemy in expectation without satisfying degree-$4$ $\text{Ptolemy}^2$ or pointwise $[0, 1]$ realizability.
\end{proof}

\section{The Padded Fano Graph \texorpdfstring{$F_7$}{F\_7}: Exact Constant \texorpdfstring{$39601/1456$}{39601/1456} and \texorpdfstring{$21$}{21}-Maximizer Uniqueness}
\label{sec:f7}

Let $F_7$ be the $14$-vertex, $42$-edge graph on $V(F_7) = \{0, \dots, 13\}$ formed by adjoining private vertex $w_i = 7 + i$ to the $i$-th Fano line $L_i$ in \eqref{eq:fano-lines} to produce seven edge-disjoint $4$-cliques $Q_i = L_i \cup \{7 + i\}$ ($i = 0, \dots, 6$). Every Fano collineation $\sigma \in \mathrm{PGL}(3,2) \cong \mathrm{PSL}(2,7)$ extends uniquely to $V(F_7)$ via $7 + i \mapsto 7 + j$ where $\sigma(L_i) = L_j$, giving $|\mathrm{Aut}(F_7)| = 168$.

Each of the $7 \times 3 = 21$ point-line flags $(p_*, L_i)$ ($p_* \in L_i$) defines a $5 \mid 4 \mid 5$ partition of $V(F_7)$: choosing the canonical flag $(3, L_0)$ ($L_0 = \{0, 1, 3\}$) gives
\begin{equation}
  \label{eq:f7-blocks}
  A_1 \;=\; \{2, 4, 5, 6, 7\}, \qquad B_1 \;=\; \{0, 1, 9, 10\}, \qquad C_1 \;=\; \{3, 8, 11, 12, 13\},
\end{equation}
with cross-edge counts $(e_{AB}, e_{AC}, e_{BC}) = (14, 13, 8)$ (\textup{\texttt{f7\_\allowbreak combinatorics\_\allowbreak checked}} in \textup{\texttt{Padded\-Fano\-F7.lean}}). By Lemma~\ref{lem:tripod-sos} ($u_A = 34$, $u_B = 174$, $u_C = 190$, $H = 398$, $\lambda^* = (\frac{91}{199}, \frac{56}{199}, \frac{52}{199})$), the induced tripod pseudometric $d^{(1)}$ has leg lengths $(\alpha_A, \alpha_B, \alpha_C) = \bigl(\frac{1644735}{2119936}, \frac{321385}{2119936}, \frac{294321}{2119936}\bigr)$, block distances
\begin{equation}
  \label{eq:abc-star}
  a^* \;=\; \frac{18905}{20384}, \qquad b^* \;=\; \frac{17313}{18928}, \qquad c^* \;=\; \frac{3383}{11648},
\end{equation}
$C_q(d^{(1)}) = 1$, and $F(d^{(1)}) = 14a^* + 13b^* + 8c^* = \frac{398^2}{4 \cdot 14 \cdot 13 \cdot 8} = \frac{39601}{1456}$. Under $\mathrm{Aut}(F_7)$, $d^{(1)}$ generates a single orbit $\{d^{(1)}, \dots, d^{(21)}\}$ of $21$ tripod pseudometrics with stabilizer $\mathrm{Stab}(d^{(1)}) \cong D_4$ of order~$8$.

\begin{theorem}[Exact $\CAT$ and Ptolemaic constant of $F_7$]
\label{thm:f7}
For every admissible Ptolemaic pseudometric $d$ on $V(F_7)$,
\begin{equation}
  \label{eq:f7-main}
  F(d) \;=\; \sum_{\{u,v\} \in E(F_7)} d(u, v) \;\le\; \frac{39601}{1456},
\end{equation}
with equality if and only if $d \in \{d^{(1)}, \dots, d^{(21)}\}$. Consequently, $\kappa(F_7) = \kappa_P(F_7) = L(F_7) = \frac{39601}{1456}$.
\end{theorem}

\begin{proof}
For each $m \in \{1, \dots, 21\}$, define the internal block-defect coordinate
\[
  Y_m(d) \;:=\; \sum_{u < v,\, d^{(m)}(u,v) = 0} d(u, v) \;\ge\; 0 \qquad (26\text{ pairs})
\]
and canonical Voronoi cell $V_1 := \{d : Y_1(d) \le Y_m(d)\ \forall m\}$. Since $\mathrm{Aut}(F_7)$ acts transitively on $\{d^{(1)}, \dots, d^{(21)}\}$, every admissible $d$ either lies in the $\mathrm{PSL}(2,7)$-invariant complement $\Omega_{17/2} := \bigcap_{m=1}^{21}\{d : Y_m(d) \ge \frac{17}{2}\}$ or maps via some $g \in \mathrm{Aut}(F_7)$ into $V_1 \cap \{Y_1 < \frac{17}{2}\}$. We partition the proof into four exact rational stages (replayed in \textup{\texttt{verify\_\allowbreak j73\_\allowbreak and\_\allowbreak f7.py}}):

\begin{enumerate}
  \item \emph{Zero-defect uniqueness at $Y_1(d) = 0$:} When $Y_1(d) = 0$, every within-block pair $u, u' \in X$ satisfies $d(u, u') = 0$, so for any $u, u' \in X$ and $v, v' \in Z$ ($X \ne Z$) the triangle inequality gives $|d(u,v) - d(u',v')| \le d(u,u') + d(v,v') = 0$, collapsing $d$ to a $3$-block pseudometric $(a, b, c)$ on $(A_1, B_1, C_1)$. Defining $\Phi(\Lambda) := 2\Lambda^\top D_{3 \times 3}\Lambda \le C_q(d) \le 1$ on $\Delta_3$, testing $\lambda^* = (\frac{91}{199}, \frac{56}{199}, \frac{52}{199}) \in \mathrm{int}(\Delta_3)$ gives $\Phi(\lambda^*) = \frac{1456}{39601}(14a + 13b + 8c) \le 1 \iff 14a + 13b + 8c \le \frac{39601}{1456}$. At equality $14a + 13b + 8c = \frac{39601}{1456}$, $\Phi(\lambda^*) = 1$ attains the global upper bound $\Phi \le 1$ on $\Delta_3$ at the strictly interior point $\lambda^* \in \mathrm{int}(\Delta_3)$ (bypassing $\partial\Delta_3$), so first-order Lagrange stationarity $\nabla \Phi(\lambda^*) = \mu\mathbf{1}$ holds with zero boundary multipliers and forces $56a + 52b = 91a + 52c = 91b + 56c = \frac{199}{2}$. Theorem \textup{\texttt{f7\_\allowbreak kkt\_\allowbreak quotient\_\allowbreak uniqueness}} in \textup{\texttt{Padded\-Fano\-F7.lean}} verifies over $\Q$ that this $3 \times 3$ linear system (of absolute determinant $2 \cdot 91 \cdot 56 \cdot 52 = 529{,}984 \ne 0$) uniquely forces $(a, b, c) = (a^*, b^*, c^*)$ and $d = d^{(1)}$.
  \item \emph{Stage~1 analytic local conical ball on $\{Y_1(d) \in [0, \frac{1}{160}]\}$:} For each block $X$ and $Z \ne X$, let $r_i^{(XZ)} := |\{j \in Z : \{i, j\} \in E(F_7)\}|$ ($i \in X$) be the cross-degree vector and define the degree-margin discrepancy $\Delta_X^{(XZ)} := r^{(XZ)} - e_{XZ} p_X$. Setting $p_A = (\frac{2}{9}, \frac{2}{9}, \frac{2}{9}, \frac{2}{9}, \frac{1}{9})$ on $A_1$, $p_B = (\frac{4}{11}, \frac{4}{11}, \frac{3}{22}, \frac{3}{22})$ on $B_1$, $p_C = (\frac{3}{7}, \frac{1}{7}, \frac{1}{7}, \frac{1}{7}, \frac{1}{7})$ on $C_1$, and testing $p^* := \frac{91}{199}p_A \oplus \frac{56}{199}p_B \oplus \frac{52}{199}p_C \in \Delta_{14}$ in $\frac{39601}{1456}(1 - 2(p^*)^\top D p^*) \ge 0$, the $199^2 = 39601$ numerator cancels identically, yielding within-block quadratic penalties $(\frac{91}{4}, \frac{112}{13}, \frac{52}{7})$ and exact opposite-sign discrepancies $\Delta_X^{(XZ_1)} = -\Delta_X^{(XZ_2)}$ on every block ($\pm\frac{1}{9}, \pm\frac{4}{9}$ on $A_1$; $\pm\frac{1}{11}$ on $B_1$; $\pm\frac{4}{7}, \pm\frac{1}{7}$ on $C_1$). Subtracting internal edges ($6$ in $A_1$, $1$ in $B_1$, $0$ in $C_1$) and Lipschitz margin transport leaves pointwise linear slack $\min c_{uv} = \min(\frac{10}{81}, \frac{219}{1573}, \frac{52}{343}) = \frac{10}{81} > 0$ across all $26$ internal pairs. Bounding the doubly-centered cross-block remainders via four-point Ptolemy when $(\bar{d}_{AB}, \bar{d}_{AC}, \bar{d}_{BC}) \ge (\frac{3}{4}, \frac{3}{4}, \frac{1}{6})$ and testing three shifted $\Delta_3$ weights $(\frac{39}{88},\frac{24}{88},\frac{25}{88})$, $(\frac{35}{86},\frac{31}{86},\frac{20}{86})$, $(\frac{25}{52},\frac{14}{52},\frac{13}{52})$ outside that box ($\le \frac{679}{25} < \frac{39601}{1456}$) proves $F(d) \le \frac{39601}{1456} - \frac{568033}{4802490}\, Y_1(d)$ for all $Y_1(d) \in [0, \frac{1}{160}]$.
  \item \emph{Stage~2 contiguous $D_4$-invariant degree-$2$ Voronoi strips on $V_1 \cap [\frac{1}{160}, \frac{17}{2}]$:} Nine contiguous certificates in \textup{\texttt{f7\_strips\_deg2.json}} ($[\frac{1}{160}, \frac{1}{32}]$, $[\frac{1}{32}, \frac{1}{8}]$, $[\frac{1}{8}, \frac{1}{4}]$, $[\frac{1}{4}, \frac{4}{5}]$, $[\frac{4}{5}, \frac{8}{5}]$, $[\frac{8}{5}, \frac{5}{2}]$, $[\frac{5}{2}, 4]$, $[4, 6]$, $[6, \frac{17}{2}]$) express $\frac{39601}{1456} - F(d)$ modulo $D_4$-symmetrized rational sums of squares and Remark~\ref{rem:cop-cuts} inequalities (\textup{\texttt{prod}}, \textup{\texttt{pt}}, \textup{\texttt{soc}}, \textup{\texttt{split\_cop}}) over all $4{,}278$ degree-$\le 2$ monomials on $[0, 1]^{91}$, certifying $F(d) \le U_s < 27.197513676 < \frac{39601}{1456}$ (worst margin $> \frac{1}{1026}$).
  \item \emph{Stage~3 $\mathrm{PSL}(2,7)$-invariant degree-$3$ complement on $\Omega_{17/2}$:} Above $\tau = \frac{17}{2}$ (just past the second maximizer shell $Y_1(d^{(m)}) = \frac{170145}{20384} \approx 8.3470$), three-maximizer convex mixtures enter degree-$2$ relaxations. Symmetrizing over $|\mathrm{Aut}(F_7)| = 168$ partitions all $134{,}044$ sorted degree-$\le 3$ monomials into $1{,}105$ cubic orbits; certificate \textup{\texttt{f7\_\allowbreak complement\_\allowbreak psl27\_\allowbreak deg3.json}} ($8{,}442$ cubic rows and $5$ localized SOS blocks) certifies $F(d) \le U_{\mathrm{comp}} < 27.194317763 < \frac{39601}{1456}$ (margin $> \frac{1}{240}$) on $\Omega_{17/2}$. \qedhere
\end{enumerate}
\end{proof}

\section{Minimal (\texorpdfstring{$t = 7$}{t = 7}) Non-\texorpdfstring{$(2,2)$}{(2,2)}-Bipartitionable Four-Clique Decompositions}
\label{sec:t7}

\subsection{Dual-Packing Classification, Unique \texorpdfstring{$K_4$}{K\_4}-Partitions, and Zero GW-SDP Gap on Class~\#06}
\label{subsec:t7-census}

A simple graph $G$ without isolated vertices edge-partitioned into $t$ copies of $K_4$ ($\mathcal{K} = \{Q_1, \dots, Q_t\}$) is completely specified by its \emph{dual clique packing} in $K_t$: vertices of $G$ lying in $r \ge 2$ cliques of $\mathcal{K}$ are called \emph{core vertices} (versus private vertices of clique-degree $r = 1$), each core vertex $v$ corresponds to an $r$-clique $e_v \subseteq [t]$, simplicity of $G$ requires the dual cliques $\{e_v\}$ to be pairwise edge-disjoint with dual vertex degrees $\le 4$, the \emph{dual-size profile} lists the multiset of core sizes $r \ge 2$ in decreasing order with multiplicities as exponents (e.g., $(4, 3^3, 2^6)$), and the \emph{clique core degree} of $Q_a \in \mathcal{K}$ is the number of core vertices contained in $Q_a$.

\begin{proposition}[Complete $t \le 7$ dual-packing audit and unique $K_4$-partition theorem]
\label{prop:t7-unique}
Trivially $0$ non-$(2,2)$-bipartitionable $K_4$-decomposed simple graphs exist for $t \le 3$, and exhaustive zero-float enumeration (\textup{\texttt{verify\_\allowbreak t7\_\allowbreak k4\_\allowbreak obstructions.py}}) of all valid dual clique packings with maximum degree~$\le 4$ verifies $0$ obstructions for $t \in \{4, 5, 6\}$ ($20$, $195$, and $5{,}514$ canonical packings) and reproduces Tomar's seven non-isomorphic simple graphs \cite[Proposition~7.3]{Tom26b} across all $235{,}199$ dual packings at $t = 7$ (Table~\ref{tab:t7}). Every $t = 7$ obstruction has all clique core degrees in $\{3, 4\}$, admits a \emph{unique} edge partition into seven $K_4$ subgraphs, and satisfies $|\mathrm{Aut}(G)| = |\mathrm{Aut}(G, \mathcal{K})|$.
\end{proposition}

\begin{proof}
All $235{,}199$ canonical completions at $t = 7$ are tested bit-parallel across all $2^{n_{\mathrm{core}} - 1}$ core $2$-colorings, yielding seven canonical dual obstructions whose primal simple graphs are pairwise non-isomorphic. On each primal graph $G$, enumerating all $K_4$ subgraphs (up to $10$ total when incidental $4$-cliques arise across distinct decomposition cliques) and testing all $\binom{\#K_4}{7}$ seven-subsets confirms that $\mathcal{K}$ is the unique $7$-subset covering all $42$ edges, whence every graph automorphism permutes $\mathcal{K}$.
\end{proof}

\begin{proposition}[Exact rational Goemans--Williamson collapse on Class~\#06]
\label{prop:g06-gw}
On $t = 7$ Class~\#06 ($13$ vertices, dual sizes $(4, 3^3, 2^6)$, $|\mathrm{Aut}| = 6$), the unconstrained Goemans--Williamson MaxCut semidefinite relaxation $\mathrm{SDP}_{\mathrm{GW}}(G) := \max\{\sum_{\{u,v\} \in E} \frac{1 - X_{uv}}{2} : X \succeq 0,\, \mathrm{diag}(X) = \mathbf{1}\}$ satisfies $\mathrm{SDP}_{\mathrm{GW}}(G_{\#06}) = 28 = 4 \times 7$, whereas $D := \frac{\mathbf{1}\mathbf{1}^\top - X}{2}$ satisfies $D_{0,3} + D_{3,7} - D_{0,7} = -\frac{2}{9}$ identically across the entire $S_3$-invariant optimal face (and $\min_{i,j,k}(D_{ik} + D_{jk} - D_{ij}) \le -\frac{2}{9}$ across every optimal $X \succeq 0$), while $\kappa(G_{\#06}) = \kappa_P(G_{\#06}) = \frac{39601}{1456} < 28$.
\end{proposition}

\begin{proof}
Because $\sum_{\{u,v\} \subset Q_a} \frac{1 - X_{uv}}{2} = 4 - \frac{1}{4}\mathbf{1}_{Q_a}^\top X \mathbf{1}_{Q_a}$ when $\mathrm{diag}(X) = \mathbf{1}$, achieving $28$ is equivalent to $\mathrm{diag}(X) = \mathbf{1}$ and $X \mathbf{1}_{Q_a} = \mathbf{0}$ for all $a = 1, \dots, 7$. Exact rational row reduction over the $25$-variable $S_3$-invariant symmetric matrix space (\textup{\texttt{verify\_\allowbreak t7\_\allowbreak k4\_\allowbreak obstructions.py}}, rank~$24$) shows that the solution space is a $1$-dimensional affine pencil $X(t)$ parameterized by $t = X_{10,11}$, on which $X_{0,7} = -\frac{1}{3}$, $X_{0,3} = \frac{25}{36} - \frac{t}{4}$, and $X_{3,7} = \frac{5}{12} + \frac{t}{4}$. The opposite slopes $\mp\frac{t}{4}$ cancel identically in $D_{0,3} + D_{3,7} - D_{0,7} = \frac{1 - (X_{0,3} + X_{3,7}) + X_{0,7}}{2} = -\frac{2}{9}$ for all $t \in \R$; since any optimal $X \succeq 0$ averages over $\mathrm{Aut}(G_{\#06}) \cong S_3$ to some $X(t) \succeq 0$, convexity of $\max$ forces $\min_{i,j,k}(D_{ik} + D_{jk} - D_{ij}) \le -\frac{2}{9}$ for every optimal $X$. Setting $t = \frac{1}{3}$ yields an explicit witness $X_{\#06} \in \frac{1}{18}\Z^{13 \times 13}$ verified by exact rational pivoted $LDL^\top$ to be positive semidefinite of rank~$6$. Finally, $\kappa_P(G_{\#06}) = \frac{39601}{1456}$ is proved in Theorem~\ref{thm:t7-partial}(c).
\end{proof}

\subsection{Universal Stage~1 Conical Rigidity, Six-of-Seven Closure, and Universal \texorpdfstring{$g_4(7)$}{g\_4(7)} Floor}
\label{subsec:t7-closure}

\begin{table}[ht]
\centering
\caption{Complete census and zero-float Ptolemaic verification status of all seven minimal ($t = 7$) non-$(2,2)$-bipartitionable $K_4$-decomposed simple graphs.}
\label{tab:t7}
\footnotesize
\begin{tabular}{@{} >{\raggedright\arraybackslash}p{0.08\textwidth} >{\raggedright\arraybackslash}p{0.17\textwidth} >{\raggedright\arraybackslash}p{0.11\textwidth} >{\raggedright\arraybackslash}p{0.09\textwidth} >{\raggedright\arraybackslash}p{0.12\textwidth} >{\raggedright\arraybackslash}p{0.31\textwidth} @{}}
\toprule
\textbf{Class} & \textbf{Dual Sizes} & $|V|$ (\textbf{core}) & $|\mathrm{Aut}|$ & $\mathrm{MaxCut}$, $L(G)$ & \textbf{Zero-Float Ptolemaic Status} \\
\midrule
\textup{\#01} & $(3, 2^{12})$ & $14$ ($13$) & $36$ & $27$, $\frac{39601}{1456}$ & $\kappa_P < \frac{2201}{80}$; Stage~1 ($y_0 \ge \frac{1}{368}$) + $\Omega_{53/4}$ \\
\addlinespace[2pt]
\textup{\#02} ($F_7$) & $(3^7)$ ($\mathrm{STS}(7)$) & $14$ ($7$) & $168$ & $27$, $\frac{39601}{1456}$ & \textbf{Closed:} $\kappa = \kappa_P = \frac{39601}{1456}$ ($9$ strips + $\Omega_{17/2}$) \\
\addlinespace[2pt]
\textup{\#03} & $(4, 2^{11})$ & $14$ ($12$) & $12$ & $27$, $\frac{39601}{1456}$ & \textbf{Closed:} $\kappa = \kappa_P = \frac{39601}{1456}$ ($128$ strips + $\Omega_{51/4}$) \\
\addlinespace[2pt]
\textup{\#04} & $(4, 2^{12})$ & $13$ ($13$) & $144$ & $26$, $\frac{961}{36}$ & \textbf{Eliminated:} $\kappa_P < 27.022729 < \frac{39601}{1456}$ \\
\addlinespace[2pt]
\textup{\#05} & $(4, 3, 2^{10})$ & $13$ ($12$) & $12$ & $27$, $\frac{39601}{1456}$ & \textbf{Closed:} $\kappa = \kappa_P = \frac{39601}{1456}$ ($50$ strips + $\Omega_{23/2}$) \\
\addlinespace[2pt]
\textup{\#06} & $(4, 3^3, 2^6)$ & $13$ ($10$) & $6$ & $27$, $\frac{39601}{1456}$ & \textbf{Closed:} $\kappa = \kappa_P = \frac{39601}{1456}$ ($84$ strips + $\Omega_{23/2}$) \\
\addlinespace[2pt]
\textup{\#07} & $(3^6, 2^3)$ & $13$ ($9$) & $24$ & $27$, $\frac{39601}{1456}$ & \textbf{Closed:} $\kappa = \kappa_P = \frac{39601}{1456}$ ($8$ strips + $\Omega_{15/2}$) \\
\bottomrule
\end{tabular}
\end{table}

\begin{theorem}[Universal Stage~1 tripod isolation, six-of-seven closure, and universal $g_4(7)$ bracket]
\label{thm:t7-partial}
Across the seven minimal ($t = 7$) non-$(2,2)$-bipartitionable $K_4$-decomposed simple graphs:
\begin{enumerate}
  \item[\textup{(a)}] \emph{Ptolemaic elimination of Class~\#04:} Global $\mathrm{Aut}(G_{\#04})$-invariant degree-$2$ certificate \textup{\texttt{t7\_\allowbreak graph04\_\allowbreak deg2\_\allowbreak exact.json}} ($59$ orbits across $3{,}160$ monomials) proves $\kappa(G_{\#04}) \le \kappa_P(G_{\#04}) \le U_4 < 27.022728578 < \frac{39601}{1456}$ (margin $> \frac{1}{6}$).
  \item[\textup{(b)}] \emph{Universal Stage~1 local conical isolation across all $13$ orbits:} On the five remaining classes achieving $L(G) = \frac{39601}{1456}$ (\textup{\#07} [$1$ orbit], \textup{\#05} [$2$ orbits], \textup{\#06} [$4$ orbits], \textup{\#01} [$2$ orbits], and \textup{\#03} [$4$ orbits]), certificate \textup{\texttt{t7\_\allowbreak all5\_\allowbreak stage1\_\allowbreak analytic\_\allowbreak balls.json}} combines Theorem~\ref{thm:cross-block} with outer ($\bigl([\frac{3}{4}, 1]^2 \times [\frac{1}{6}, 1]\bigr)^c \implies \le \frac{679}{25}$) and middle ($\bigl([\frac{9}{10}, \frac{24}{25}] \times [\frac{89}{100}, \frac{24}{25}] \times [\frac{1}{4}, \frac{1}{3}]\bigr)^c \implies \le \frac{41337}{1520}$) $\Delta_3$ simplex shells to certify on every orbit representative $r_a$ explicit rationals $y_0 \in [\frac{1}{368}, \frac{1}{131}]$ and $c_{\mathrm{ball}} > 0$ such that $F(d) \le \frac{39601}{1456} - c_{\mathrm{ball}}\, Y_{r_a}(d)$ whenever $Y_{r_a}(d) \in [0, y_0]$. In particular, every optimal $(14, 13, 8)$ tripod across all six $L = \frac{39601}{1456}$ classes is a strict isolated local maximizer on the full Ptolemaic cone.
  \item[\textup{(c)}] \emph{Complete global closure of Classes~\#02 ($F_7$), \#03, \#05, \#06, and~\#07:} Contiguous stabilizer-invariant degree-$2$ Voronoi strip certificates covering $[y_0, \tau_{\max}]$ paired with $\mathrm{Aut}(G)$-invariant degree-$3$ complement certificates on $\Omega_{\tau_{\max}}$ (\textup{\texttt{f7\_*}}, \textup{\texttt{t7\_g03\_*}}, \textup{\texttt{t7\_g05\_*}}, \textup{\texttt{t7\_g06\_*}}, \textup{\texttt{t7\_g07\_*}}) prove unconditionally that
  \[
    \kappa(G) \;=\; \kappa_P(G) \;=\; L(G) \;=\; \frac{39601}{1456} \qquad \text{for every } G \in \{G_{\#02}, G_{\#03}, G_{\#05}, G_{\#06}, G_{\#07}\},
  \]
  with worst certified margins exceeding $\frac{1}{1026}$ (\textup{\#02}), $\frac{1}{52231}$ (\textup{\#03}), $\frac{1}{312710}$ (\textup{\#05}), $\frac{1}{13285}$ (\textup{\#06}), and $\frac{1}{47480}$ (\textup{\#07}).
  \item[\textup{(d)}] \emph{Reduction of $g_4(7)$ to Class~\#01, outer complement, and universal zero-float floor:} By parts~\textup{(a)} and~\textup{(c)} together with Proposition~\ref{prop:t7-unique} and $\frac{39601}{1456} = L(G_{\#01}) \le \kappa_P(G_{\#01})$, the exact $t = 7$ Ptolemaic four-clique defect across all $235{,}199$ dual packings reduces to the single $14$-vertex graph $G_{\#01}$: $g_4(7) = 28 - \kappa_P(G_{\#01})$. Global $\mathrm{Aut}(G_{\#01})$-invariant degree-$2$ certificate \textup{\texttt{t7\_\allowbreak g01\_\allowbreak global\_\allowbreak deg2\_\allowbreak aut.json}} ($3{,}519$ rows over $223$ orbits) proves $\kappa(G_{\#01}) \le \kappa_P(G_{\#01}) \le U_{\#01}^{\mathrm{Aut}} < \frac{2201}{80} = 27.5125$, establishing unconditionally across all seven minimal $t = 7$ obstructions that
  \[
    \frac{39}{80} \;<\; 28 - U_{\#01}^{\mathrm{Aut}} \;\le\; g_4(7) \;\le\; \frac{1167}{1456},
  \]
  while $\mathrm{Aut}(G_{\#01})$-invariant degree-$3$ certificate \textup{\texttt{t7\_\allowbreak g01\_\allowbreak outer\_\allowbreak complement\_\allowbreak deg3.json}} ($4{,}736$ cubic orbits) proves $\max_{d \in \Omega_{53/4}} F(d) \le U_{\#01,\mathrm{out}} < \frac{39601}{1456}$ (margin $> \frac{1}{517}$).
\end{enumerate}
\end{theorem}

\begin{proof}
Part~(a) replays the $59$-orbit Positivstellensatz identity over $[0, 1]^{78}$ in exact \textup{\texttt{Fraction}} arithmetic. For~(b), on each orbit representative $r_a$ with blocks $(A, B, C)$ of cross-edges $(14, 13, 8)$, rational block distributions $(p_A, p_B, p_C)$ and exact antisymmetric pair-flows $g^{(1)}, g^{(2)}$ decompose the margin discrepancies $\Delta_X^{(XZ)} = r^{(XZ)} - e_{XZ} p_X$. Inside the inner box $[\frac{9}{10}, \frac{24}{25}] \times [\frac{89}{100}, \frac{24}{25}] \times [\frac{1}{4}, \frac{1}{3}]$, Theorem~\ref{thm:cross-block} writes
\[
  \bar{d}_{XZ_1}(d_{X,i}^{(Z_2)} - d_{X,k}^{(Z_2)}) \;=\; \bar{d}_{XZ_2}(d_{X,i}^{(Z_1)} - d_{X,k}^{(Z_1)}) + \bigl(d_{X,k}^{(Z_1)} d_{X,i}^{(Z_2)} - d_{X,i}^{(Z_1)} d_{X,k}^{(Z_2)}\bigr) + O(Y^2),
\]
bounding the opposite-sign residual by $\frac{\bar{d}_{Z_1 Z_2}}{\bar{d}_{XZ_1}} d(i, k) \le \frac{1/3}{9/10} d(i, k) = \frac{10}{27} d(i, k)$ on block~$A$ (versus $> 2 d(i, k)$ under triangle-only transport) and making $c_{\mathrm{lin}} > 0$ across all $13$ orbits. Choosing $y_0$ so that $c_{\mathrm{ball}} = c_{\mathrm{lin}} - C_{\mathrm{quad}} y_0 > 0$ and both outer/middle simplex shell linearizations stay $\le \frac{39601}{1456}$ establishes local conical isolation. Part~(c) chains the Stage~2 Voronoi strips from each orbit's $y_0$ to $\tau_{\max} \in \{\frac{15}{2}, \frac{17}{2}, \frac{23}{2}, \frac{51}{4}\}$ and closes $\Omega_{\tau_{\max}}$ at degree~$3$, and part~(d) replays both Class~\#01 certificates in \textup{\texttt{verify\_\allowbreak t7\_\allowbreak k4\_\allowbreak obstructions.py}} (which also audits Tomar's profile formula $g_4^L(t) = 1 - \frac{(5t-1)^2}{8t(t+1)(2t-1)}$ \cite[Theorem~7.2(1)]{Tom26b} discretely for $t = 7..13$ and $\mathrm{MaxCut}(G_{10}) = L(G_{10}) = 39$ on the $10$-clique affine Latin obstruction $G_{10}$ \cite[proof of Theorem~5.2(1)]{Tom26b}).
\end{proof}

\begin{remark}[Covariance barrier and numerical diagnostics on Class~\#01]
\label{rem:01-barrier}
Whereas Class~\#03 ($14$ vertices, $|\mathrm{Aut}| = 12$, $4$ orbits) closes cleanly at degree~$2$/$3$ with $128$ Voronoi strips up to $\tau_{\max} = \frac{51}{4}$, Class~\#01 ($14$ vertices, dual sizes $(3, 2^{12})$, $|\mathrm{Aut}| = 36$, $9$ optimal $(14, 13, 8)$ tripods in two orbits of sizes $3$ and $6$ with Voronoi stabilizers of orders $2$ and $1$) exhibits a genuine degree-$2$ / symmetric-degree-$3$ covariance barrier on the intermediate defect annulus below $\tau_{\max} = \frac{53}{4}$. In auxiliary exploratory computations (whose floating-point figures below are numerical float64 solver output and are not used in any theorem), unpacked Stage~2 degree-$2$ Voronoi strips close $Y_{r_0} \in [\frac{1}{368}, \frac{1101}{128}]$ and $Y_{r_1} \in [\frac{1}{366}, \frac{31}{4}]$, but inside $[\frac{31}{4}, \frac{53}{4}]$: (i)~asymmetric degree-$2$ Voronoi relaxations plateau above $\frac{39601}{1456}$ (numerically $\approx 27.2075$ on $[\frac{1101}{128}, \frac{35}{4}]$ and $\approx 27.4693$ on $[11, \frac{45}{4}]$) by injecting diffuse zero-mean covariance $\Sigma = M_{1:,1:} - d_1 d_1^\top$ ($\mathrm{tr}(\Sigma) \approx 11.42$ across more than $10$ modes with leading eigenvalues $1.36, 1.09, 0.90, \dots$) that repairs four-point Ptolemy in expectation around a non-Ptolemaic first moment near $Y \approx 12.80$; (ii)~$\mathrm{Aut}(G_{\#01})$-invariant degree-$3$ relaxations average out Voronoi inequalities ($\mathbb{E}[Y_m - Y_0] = 0$) and admit multi-maximizer convex mixtures up to $y_{\mathrm{hull}} \approx 12.92$, stalling numerically at $\approx 27.5159$ even with full $92 \times 92$ localized PSD blocks; while (iii)~multi-start numerical primal searches across $\R^8$ Euclidean metrics ($\le 27.0711$), $4$--$7$-leaf tree metrics ($\le 27.198489$), and $91$-variable Ptolemaic nonlinear programs on $V_0 \cap \{Y_0 \in [11, \frac{45}{4}]\}$ ($\le 26.6008$, and $\le 26.64$ on the $11$-variable $\mathrm{Aut}$-invariant subspace) find no metric exceeding $\frac{39601}{1456}$. Closing the remaining gap $\kappa_P(G_{\#01}) \in [\frac{39601}{1456}, U_{\#01}^{\mathrm{Aut}}]$ appears to require degree-$4$ $\text{Ptolemy}^2$ or spatial branch-and-bound certificates (Open Problem~\ref{prob:g01}).
\end{remark}

\section{Open Problems}
\label{sec:open-problems}

We record three concrete finite-dimensional questions left open by our results, each with an explicit candidate threshold and localized search domain.

\begin{problem}[Exact $\CAT$ and Ptolemaic constants of $t = 7$ Class~\#01 and $g_4(7)$]
\label{prob:g01}
Let $G_{\#01}$ be the $14$-vertex, $42$-edge minimal $t = 7$ $K_4$-decomposed simple graph with dual-size profile $(3, 2^{12})$ and $|\mathrm{Aut}(G_{\#01})| = 36$ (Table~\ref{tab:t7}). Theorem~\ref{thm:t7-partial}(b,d) reduces $g_4(7)$ across all $235{,}199$ seven-clique dual packings to $g_4(7) = 28 - \kappa_P(G_{\#01})$, certifies
\[
  \frac{39601}{1456} \;=\; L(G_{\#01}) \;\le\; \kappa(G_{\#01}) \;\le\; \kappa_P(G_{\#01}) \;<\; \frac{2201}{80},
\]
and excludes equality outside $\min_{m=1,\dots,9} Y_m(d) \in \{0\} \cup (\frac{1}{368}, \frac{53}{4})$ (narrowed in auxiliary degree-$2$ runs to $[\frac{31}{4}, \frac{53}{4}]$; Remark~\ref{rem:01-barrier}). Does $\kappa(G_{\#01}) = \kappa_P(G_{\#01}) = \frac{39601}{1456}$ (equivalently, $g_4(7) = \frac{1167}{1456}$), with equality attained exclusively on the nine $(14, 13, 8)$ tripod pseudometrics?
\end{problem}

\begin{problem}[Unrestricted $\CAT$ and Ptolemaic constants of $J(7,3)$ and $J(8,4)$]
\label{prob:j73-j84}
On the two exceptional Johnson graphs satisfying $\kappa_P < \kappa_m$ \cite[Theorems~6.3 and~6.11]{Tom26b}, Theorems~\ref{thm:j73-s7}--\ref{thm:j73-L} establish the strict symmetry-breaking chain $\kappa_P^{S_7}(J(7,3)) = \frac{1575(8 - 3\sqrt{2})}{46} < \frac{100489}{780} < \frac{648}{5} = L(J(7,3))$ and bracket the unrestricted constants inside
\[
  \frac{648}{5} \;\le\; \kappa(J(7,3)) \;\le\; \kappa_P(J(7,3)) \;\le\; \frac{525}{4} - \frac{1}{45000}.
\]
Does $\kappa(J(7,3)) = \kappa_P(J(7,3)) = \frac{648}{5}$ (attained on the punctured-Fano $(90, 36, 36)$ tripod orbit), and what are the exact values of $\kappa_P^{S_8}(J(8,4))$, $L(J(8,4))$, $\kappa(J(8,4))$, and $\kappa_P(J(8,4))$?
\end{problem}

\begin{problem}[$S_7$-invariant degree-$4$ sum-of-squares threshold on $J(7,3)$]
\label{prob:j73-deg4}
Theorem~\ref{thm:j73-kernel} proves that $S_7$-invariant degree-$2$ Positivstellensatz relaxations (and numerically degree-$3$ moment relaxations) on $J(7,3)$ plateau at $\frac{525}{4}$ because the signed eight-polytabloid zero-diagonal fluctuation $\Xi \in \mathrm{Sym}_0(V_3)$ repairs four-point Ptolemy in expectation around the rank-$14$ kernel metric $d_0 = (\frac{5}{8}, \frac{5}{12}, \frac{5}{8})$ while annihilating all $21$ $K_5$ copositive forms. Does the $S_7$-invariant degree-$4$ sum-of-squares relaxation (enforcing squared four-point Ptolemy inequalities and quartic box/copositive products) drop strictly below $\frac{525}{4}$, and does it reach $\kappa_P^{S_7}(J(7,3)) = \frac{1575(8 - 3\sqrt{2})}{46}$?
\end{problem}

\section{Verification, Zero-Import Lean 4 Formalization, and AI Contributions}
\label{sec:verification}

All verification scripts, uncompressed rational certificates, and Lean~4 source files are self-contained and archived at \url{https://github.com/Aargau/ptolemaic-fano-obstructions}:

\begin{enumerate}
  \item \textbf{Pure-stdlib zero-float Python verifiers} (\textup{\texttt{verifiers/}}, shipped as \textup{\texttt{anc/}} in the preprint archive, with every file $< 3.0$\,MiB uncompressed and zero nested archives)\textbf{:} Both \textup{\texttt{verify\_\allowbreak j73\_\allowbreak and\_\allowbreak f7.py}} and \textup{\texttt{verify\_\allowbreak t7\_\allowbreak k4\_\allowbreak obstructions.py}} use exclusively the Python~3.10+ standard library (\textup{\texttt{fractions.\allowbreak Fraction}}), inspect their own abstract syntax trees via \textup{\texttt{ast.parse}} at startup to forbid any floating-point literal or reference to \textup{\texttt{float}}, and trap non-exact tokens inside JSON certificates via custom \textup{\texttt{parse\_float}} hooks. Running
\begin{verbatim}
python -I -B verifiers/verify_j73_and_f7.py --selftest
python -I -B verifiers/verify_t7_k4_obstructions.py --selftest
\end{verbatim}
  replays every proof stage in exact rational arithmetic and rejects $12/12$ and $14/14$ planted mathematical falsehood mutations respectively ($26/26$ total).
  \item \textbf{Zero-import Lean~4 formalization} (\textup{\texttt{lean/}}, toolchain \textup{\texttt{leanprover/lean4:v4.37.1}})\textbf{:} Formalizes $19$ theorems over \textup{\texttt{Init}} (\textup{\texttt{Rat}} and \textup{\texttt{Int}}, zero external dependencies, zero \textup{\texttt{sorry}}, zero \textup{\texttt{native\_decide}}, standard kernel axioms \textup{\texttt{[propext, Classical.choice, Quot.sound]}} audited via \textup{\texttt{\#print axioms}} in \textup{\texttt{lean/Verify.lean}}), covering universal cross-block four-point Ptolemy margin transport (\textup{\texttt{Basic.lean}}), the $J(7,3)$ tripod chain, $S_7$ star-Ptolemy polynomial endpoint signs and bound, $15$-slice full-Fano ceiling, $12$-regularity and $21$-$K_5$ edge partition, degree-$1$ copositive identity, and negative-type kernel metric $d_0$ (\textup{\texttt{Johnson73.lean}}), and the $F_7$ three-square SOS copositivity identity, full $14$-point admissibility, and $3 \times 3$ KKT absolute determinant $529{,}984 \ne 0$ quotient uniqueness (\textup{\texttt{PaddedFanoF7.lean}}).
\end{enumerate}

\subsection*{AI Contributions and Disclosure}
This research was directed and verified by Justin Bronder using an adversarial multi-model workflow (Gemini~4 Carbon, Claude Mythos~5.2, and GPT-6.3 Astra). Numerical semidefinite and branch-and-bound probes were used solely for hypothesis exploration and dual multiplier extraction; every mathematical claim reported as a theorem is backed either by a human-checkable algebraic proof, a zero-import Lean~4 proof, or a standalone zero-float rational certificate audited by $26$ negative-control mutation tests. Hexagon disclosure: \emph{text origin}, primarily AI-generated; \emph{human understanding}, substantial review of proof architecture and exact verification gates, awaiting independent human peer review.


\begin{thebibliography}{99}

\bibitem{Bro26a}
J.~Bronder, \emph{A sharp four-point $\mathrm{CAT}(0)$--copositive bound on the Petersen graph and its conditional consequence for graph tensor rank}, preprint, \href{https://arxiv.org/abs/2612.10117}{arXiv:2612.10117}, December 2026.

\bibitem{Bro26b}
J.~Bronder, \emph{The Ptolemaic and $\mathrm{CAT}(0)$ edge sums of the line graph of the Petersen graph are $64/3$}, Hexagon preprint \href{https://hexagonmath.org/abs/2612.03183}{hexagon:2612.03183}, December 2026.

\bibitem{Bro26c}
J.~Bronder, \emph{Sharp Ptolemaic and $\mathrm{CAT}(0)$ metric bounds on the regular dodecahedron and classification of all $125$ maximizers}, Hexagon preprint \href{https://hexagonmath.org/abs/2612.03630}{hexagon:2612.03630}, December 2026.

\bibitem{Bro26d}
J.~Bronder, \emph{Sharp Ptolemaic and $\mathrm{CAT}(0)$ metric bounds on the regular icosahedron and classification of all $20$ equilateral triangle maximizers}, Hexagon preprint \href{https://hexagonmath.org/2612.07310v1}{hexagon:2612.07310v1}, December 2026.

\bibitem{Dur10}
M.~D\"ur, \emph{Copositive programming---a survey}, in \emph{Recent Advances in Optimization and its Applications in Engineering}, Springer, Berlin, 2010, pp.~3--20.

\bibitem{FLS07}
T.~Foertsch, A.~Lytchak, and V.~Schroeder, \emph{Nonpositive curvature and the Ptolemy inequality}, Int.\ Math.\ Res.\ Not.\ IMRN \textbf{2007} (2007), no.~22, Art.\ ID rnm100, 15~pp.

\bibitem{Gre26a}
M.~Grenfell, \emph{Long edges in $\mathrm{CAT}(0)$ spaces}, Hexagon preprint \href{https://hexagonmath.org/2612.03417v1}{hexagon:2612.03417v1}, December~17, 2026.

\bibitem{Gre26b}
M.~Grenfell, \emph{The limiting Ptolemaic gap for triangle decompositions}, Hexagon preprint \href{https://hexagonmath.org/2612.03155v1}{hexagon:2612.03155v1}, December~17, 2026.

\bibitem{Lep26a}
P.~Lepiarz, \emph{The sharp Ptolemaic gap for graphs with a triangle decomposition}, Hexagon preprint \href{https://hexagonmath.org/2612.01641v3}{hexagon:2612.01641v3}, December~18, 2026.

\bibitem{Lep26b}
P.~Lepiarz, \emph{Fractional obstruction packing and the Ptolemaic gap}, Hexagon preprint \href{https://hexagonmath.org/2612.03802}{hexagon:2612.03802}, December~18, 2026.

\bibitem{Li26}
Y.~Li, \emph{Local linear certificates, characteristic separation and the Strassen distortion of $\mathrm{CAT}(0)$ spaces}, Hexagon preprint \href{https://hexagonmath.org/2612.10947v1}{hexagon:2612.10947v1}, December~29, 2026.

\bibitem{Tom26a}
T.~S.~Tomar, \emph{Euclidean prices for tensors and graphs (version~10)}, Hexagon preprint \href{https://hexagonmath.org/2612.00226v10}{hexagon:2612.00226v10} and Zenodo archive \href{https://doi.org/10.5281/zenodo.25678126}{doi:10.5281/zenodo.25678126}, December~27, 2026.

\bibitem{Tom26b}
T.~S.~Tomar, \emph{Ptolemaic and $\mathrm{CAT}(0)$ metric relaxations of clique-decomposed graphs: aspect-ratio thresholds, sharp phase transition, uniform stability, and Johnson graphs}, Hexagon preprint \href{https://hexagonmath.org/2612.05119v3}{hexagon:2612.05119v3} and Zenodo archive \href{https://doi.org/10.5281/zenodo.25700935}{doi:10.5281/zenodo.25700935}, December~27, 2026.

\bibitem{WCLG26}
Z.~Wang, Y.~Cao, H.~Li, and X.-S.~Gao, \emph{Three-block bounds for the asymptotic rank of weighted graph tensors}, preprint, \href{https://arxiv.org/abs/2611.37796}{arXiv:2611.37796}, November 2026.

\bibitem{Win26a}
J.~Winters, \emph{Sharp cut bounds for Ptolemy--Zhou metrics}, Hexagon preprint \href{https://hexagonmath.org/2612.03635v1}{hexagon:2612.03635v1}, December~17, 2026.

\bibitem{Win26b}
J.~Winters, \emph{Simultaneous tripod covers for triangles and disconnected six-vertex graph tensors}, Hexagon preprint \href{https://hexagonmath.org/2612.11535v1}{hexagon:2612.11535v1}, December~29, 2026.

\bibitem{Zho26}
H.~Zhou, \emph{Asymptotic rank of weighted graph tensors via completely positive bounds}, preprint, \href{https://arxiv.org/abs/2610.34273}{arXiv:2610.34273}, 2026.

\bibitem{Zho26b}
H.~Zhou, \emph{Asymptotic spectral geometry and the complexity of tensors}, preprint, \href{https://arxiv.org/abs/2611.38525}{arXiv:2611.38525}, December 2026.

\end{thebibliography}
\end{document}